\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tabularx}
\usepackage[margin=1.05in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{verification}[theorem]{Finite verification}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\im}{im}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sch}{\mathbf S}
\newcommand{\rep}[2]{#1^{[#2]}}
\title{Foulkes' conjecture at the quadratic boundary\\and for the seventh, eighth and ninth symmetric powers}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that canonical Foulkes--Howe multiplication is surjective
over $\mathbb C$ in every finite dimension for $1\le a\le b$ and
$b\ge s^2-\max\{3,\lfloor s/3\rfloor-5\}$, where $s=a-1$.
For all sufficiently large $a$ we obtain the stronger bound
$b\ge s^2-\lfloor s/2-32a^{3/4}\log a\rfloor$.
A common polarization kernel reduces the problem to shapes of width
at most $s^2-1$. Interpolation on frames supplies their preimages,
using two primes to fill the remaining determinant degree.
The asymptotic bound, the explicit bound for $a\ge7500$ and the
bound $b\ge s^2-3$ in all orders are formalized in Lean~4.
We prove Foulkes' conjecture for the seventh,
eighth and ninth symmetric powers in every degree $b\ge a$, and for
the tenth when $10\le b\le18$ or $b\ge50$. Together with comparisons
in orders eleven and twelve and the known lower orders this covers
all $ab<168$. The canonical map is onto from $23,31,40,50$ in orders
seven through ten, respectively.
\end{abstract}

\section{Introduction}
For a finite-dimensional complex vector space $V$, put
\[
 A_{a,b}(V)=\Sym^a(\Sym^b V),\qquad B_{a,b}(V)=\Sym^b(\Sym^a V).
\]
Foulkes asked whether each irreducible in $A_{a,b}$ occurs in $B_{a,b}$
with at least the same multiplicity when $a\le b$ \cite{Foulkes}.
Canonical multiplication $\mu_{a,b}:B_{a,b}(V)\to A_{a,b}(V)$ is
determined by its value on products of pure powers. If $\odot$ denotes
the outer symmetric product and $u_1,\ldots,u_b\in V$, then
\[
 \mu_{a,b}(u_1^a\odot\cdots\odot u_b^a)
              =(u_1\cdots u_b)^{\odot a}.
\]
Here $u_1\cdots u_b$ is the ordinary product in the symmetric algebra
of $V$. These inputs span $B_{a,b}(V)$ since pure powers span
$\Sym^a V$. The transpose on dual spaces is the Foulkes--Howe map in
the direction of the conjectured injection. We work over $\C$ throughout.

\begin{theorem}\label{thm:uniform}
Let $1\le a\le b$ and put $s=a-1$. The map $\mu_{a,b}$ is surjective
in every finite dimension if
\[
               b\ge s^2-\max\{3,\lfloor s/3\rfloor-5\}.
\]
For all sufficiently large $a$ it is surjective in every finite
dimension if
\[
               b\ge s^2-\left\lfloor s/2-32a^{3/4}\log a\right\rfloor .
\]
\end{theorem}

The threshold on $a$ is independent of the dimension.
A separate construction at depth three covers the small orders
in the explicit bound.
\begin{theorem}\label{thm:three}
For $1\le a\le b$ and $b\ge(a-1)^2-3$, $\mu_{a,b}$ is surjective.
\end{theorem}

\begin{theorem}\label{thm:fixed}
For each $a\in\{7,8,9\}$ and each integer $b\ge a$, there is a
$\GL(V)$-equivariant embedding $A_{a,b}(V)\hookrightarrow B_{a,b}(V)$.
The same conclusion holds for $a=10$ when $10\le b\le18$ or $b\ge50$,
for $a=11$ when $11\le b\le15$, and for $(a,b)=(12,12),(12,13)$.
Moreover $\mu_{a,b}$ is surjective for $b\ge B_a$, where
\[
 (B_7,B_8,B_9,B_{10})=(23,31,40,50).
\]
\end{theorem}

In order ten the remaining degrees are $19\le b\le49$.
\begin{corollary}\label{cor:small}
Foulkes' conjecture holds for all $a\le b$ with $ab<168$, in
particular whenever $a+b\le25$. In orders $10,11,12$ it holds
for all $b\ge a$ on shapes with second part at most $18,15,13$,
respectively.
\end{corollary}

\subsection*{Previous results and the new steps}
Brion proved the eventual comparison for each fixed $a$ \cite[Corollary 1.3]{Brion}.
Evseev, Paget and Wildon computed Foulkes multiplicities by character
deflation and verified the comparison for $a+b\le19$; Wildon's tables
extend through $a+b=20$ \cite{EPW,Wildon}. Cheung, Ikenmeyer and
Mkrtchyan computed the rank of the canonical map at $(5,6)$ using
symmetrized tableaux \cite{CIM}. McKay's theorem propagates such an
injection in fixed order to all larger $b$ \cite{McKay,Ikenmeyer}.
OpenAI proved the sixth case by comparing multiplicities in a finite
window \cite{Six}; its companion paper gives canonical surjectivity for
$b\ge a(a-1)$ by polarizing diagonal vanishing on products of linear
forms \cite{Quadratic}. Sra's power-polarization lemma gives the sharper
uniform sufficient condition $b\ge(a-1)^2$ \cite[Lemma 2.1 and
Theorem 1.3]{Sra}.

\emph{The quadratic bound.} At depth $d$ below $s^2$, an annihilator
of split forms satisfies the same polarization equation with any one
column omitted. Reversing $d$ polarizations and comparing omissions
gives nilpotence of differences of differential symbols. A two-column
argument converts this into vanishing of individual shears. Euler
operators then isolate all mixed shears of order $d$. The remaining
width is $s^2-1$, independent of $d$. Taking complements leaves
degree $d-1$ in each label. At depth three we realize complementary
quadrics by rectangular invariants and their Hessians. For growing
depth we use a perfect pairing in a truncated polynomial ring to
prescribe rows independently, then lift a full-rank coefficient
matrix to characteristic zero. If $p<q$ are primes above $a$, the
four available rectangular degrees $p\pm1,q\pm1$ allow two independent
adjustments, by $q-p$ and by two. Taking $q-p$ of order
$\sqrt a\log^2 a$ makes the resulting cost comparable to the square
of the distance from depth $s/2$. The short intervals used here follow
from a Chebyshev estimate of Schoenfeld and the Lean proof of the
Riemann hypothesis \cite{Schoenfeld,GRH}.

\emph{Changing the order of a canonical seed.} McKay's theorem starts
with injectivity of an entire map. We obtain that hypothesis at a new
order from one prescribed tensor in the image of a much smaller map.
Most slots contain the same binary monomial $x^py^q$. The remaining
one or two slots carry a new letter and may also contain $x$ or $y$.
We first turn each marked argument into a pure power of its own letter.
The $x^p$ and $y^q$ in the repeated slots can then be polarized in
separate rounds, each with its own degree bound. The use of restrictions to forms divisible by fixed
linear factors has an antecedent in Kadish and Landsberg \cite{KL}.
In order ten the balanced background $x^5y^5$ uses the nonic
surjection at degree $40$. Binary branching and centering leave
58 ternary highest-weight spaces at the diagonal degree $(10,10)$.
Projecting evaluations onto these spaces makes their dimensions,
rather than the larger weight multiplicities, the sizes of the final
rank tests
(Sections~\ref{sec:transfer} and~\ref{sec:ranks}).

\emph{Comparing families of multiplicities.} The sixth-power proof already
uses signed strips, rectangular shifts, sparse final comparisons, leading
monomials of highest-weight products and simultaneous tests over row gaps modulo six \cite[Secs.~2--6]{Six}. Our octic comparison pairs a
uniform character bound at the upper corner of a parity box with a
certified target at the lower corner. For nonics we prove occurrence for
every shape with even rows below its first row, subject to the natural
nine-row restriction and $b\ge10$. We also let one of the multiplicative
factors vary throughout a box. Counting the possible splittings of a
leading monomial bounds collisions even when the factor weights vary.
These ingredients, together with second-row intervals and low-dimensional
tail computations, give complete finite coverage
(Section~\ref{sec:finite}).

\subsection*{Proofs and verification}
Section~\ref{sec:boundary} proves the kernel theorem and the
depth-three bound. Section~\ref{sec:frames} completes the proof
of Theorem~\ref{thm:uniform}. The proof of Theorem~\ref{thm:fixed} combines
the surjections of Section~\ref{sec:transfer}, the rank inputs in
Section~\ref{sec:ranks}, and the comparisons in Section~\ref{sec:finite}.
The verification programs and the Lean formalization are available at
\url{https://github.com/Galuisss/foulkes-verification}.
Appendix~\ref{sec:reproduce} gives the theorem entries and reproduction commands.

\section{Polarization and the depth-three bound}\label{sec:boundary}
Realize $A_{a,b}(V)$ as the $S_a$-fixed part of $(\Sym^b V)^{\otimes a}$.
The direct sum of these spaces over $b$ is an algebra under multiplication
in corresponding slots. In this model $\mu_{a,b}$ multiplies $b$
elements of $A_{a,1}$. Since pure $a$th powers span $\Sym^a V$,
\begin{equation}\label{eq:span}
 \im\mu_{a,b}=\operatorname{span}\{P^{\otimes a}:P=u_1\cdots u_b,\ u_i\in V\}.
 \end{equation}
A functional on $A_{a,b}$ is a symmetric $a$-linear form $T$ on
$\Sym^b V$. We encode it by $f(v_1,\ldots,v_a)=T(v_1^b,\ldots,v_a^b)$;
pure powers span, so the encoding is injective. Pieri's rule bounds the
number of rows in $A_{a,b}$ by $a$. Schur functoriality identifies each
multiplicity map in all dimensions supporting its shape. Thus it suffices
to test canonical surjectivity or compare multiplicities at $\dim V=a$.

Write $D_{x,v}=x\cdot\partial_v$ and $E_{v,x}=v\cdot\partial_x$. On a
polynomial homogeneous of degrees $d,e$ in $v,x$, respectively,
$D_{x,v}^n$ is injective if $d-e\ge n$. Indeed in each irreducible
$\mathfrak{sl}_2$ string the distance to the bottom equals the distance
to the top plus $d-e$ \cite[Lemma 2.1]{Sra}. More generally, when
$d-e=n-r$ with $1\le r\le n$, the same string calculation gives
\begin{equation}
 D_{x,v}^{\,n}H=0 \quad\Longrightarrow\quad E_{v,x}^{\,r}H=0 .
 \label{eq:critical}
\end{equation}

\subsection{Omitting a column}
Put $s=a-1$. The last step in the square-bound argument inserts
$s^2$ copies of one auxiliary vector.
Suppose $s\ge2$, $b\ge s$ and $b-s\ge(s-1)^2$. If $T$ annihilates
\eqref{eq:span}, then
\begin{equation}\label{eq:omitted}
             \prod_{i\ne k}D_{x,v_i}^{\,s} f=0
             \qquad(1\le k\le s+1).
\end{equation}
Indeed, for a product $Q$ of $b-s$ linear factors the
binary form $x^s+ct^s$ splits. Taking the coefficient of $c$ on the
split diagonal gives $T(\rep{(x^sQ)}s,t^sQ)=0$, where
$\rep{X}{s}$ denotes $s$ successive arguments equal to $X$.
In $T(\rep{(x^sQ)}s,t^b)$ transfer one $t$ to each factor variable of $Q$.
Every transfer is injective: the donor has degree at least $s+1$ and
the receiver has degree $s$. Canceling gives vanishing with last
argument $t^b$. Sra's square bound at $(s,b-s)$ and \eqref{eq:span}
then allow the $s$ copies of $Q$ to vary independently. Taking
$Q_i=v_i^{b-s}$ gives \eqref{eq:omitted} for the last slot. Symmetry
gives all the other omissions.

\subsection{The common kernel at variable depth}
Write $s=a-1$, $b=s^2-d$ and $P=2d-1$. In this subsection assume
\[
          s\ge8,\qquad 2\le d\le\max(3,\lfloor(s-3)/2\rfloor).
\]
Thus $P\le s-4$ except at $(s,P)=(8,5)$. We work with a square matrix.

\begin{theorem}\label{lem:cubic}
On polynomials of degree $b$ in each column, the common kernel of
\eqref{eq:omitted} is the sum of the isotypic components with
$\lambda_1\le b+d-1=s^2-1$. The columns need not be symmetric.
\end{theorem}

The difficulty is that the equations distinguish one column only by
omitting it. We first obtain relations between pairs of columns, then
use a coefficient argument to isolate a single column. Finally we
use the determinant to separate mixed derivatives.

\begin{lemma}\label{lem:star}
Let $g$ depend on $s$ columns, with degree $b-P$ in one column $i$
and $b$ in every other column. Suppose that for each $l\ne i$
only two-row types with second part $<P$ occur in the pair $i,l$.
If $\prod_{j=1}^s D_{x,v_j}^s g=0$ for all $x$, then $g=0$.
\end{lemma}
\begin{proof}
First consider any pair $A=(z,u),B=(w,v)$ of degrees $m,n\ge P$
with this restriction on types. Fix $H$ and write
$g_j=[z^jw^{H-j}]g$. If $g_\alpha\ne0$, $\gamma=H-\alpha$, then
among the $P$ coefficients starting at $j_0$ at least one is nonzero whenever
\[
              j_0\ge\max(0,m-n+\gamma),\qquad j_0+P-1\le\alpha .
\]
Indeed $g=D_{A,B}^{m-P+1}h/(m-P+1)!$ for some $h$ of bidegree
$(P-1,n+m-P+1)$, since each allowed two-column string contains both
weights and the polarization is nonzero between them. With $h_j$ defined
as above and $D=u\cdot\partial_v$, expansion gives, for $j_0\le j\le\alpha$,
\[
 \frac{j!(H-j)!(m-j)!}{H!}\,D^{j-j_0}g_j
 =\sum_{r=0}^{P-1}\frac{(H-r)!}{H!}
 (j)_{\underline r}(m-j)_{\underline{P-1-r}}D^{m-P+1+r-j_0}h_r .
\]
The falling factorials make the right side a polynomial of degree at
most $P-1$ in $j$. At $\alpha$ the left side is nonzero by polarization
injectivity, since $n-\gamma-m+\alpha\ge\alpha-j_0$.

Suppose $g\ne0$. Choose $l\ne i$ and a direction in which some
nonzero coefficient has degrees $A,B$ in columns $i,l$ with
$A+B\ge2b-2P+1$. Such a direction exists by taking the first-coordinate
weight equal to the first part of a nonzero pair type after a change
of basis. Fix the degrees in this direction in every column.
Initially $A\ge b-2P+1$ and $B\ge b-P+1$. Put $T=s+P-1$.

Process the other $s-2$ columns in turn. For a degree $\gamma<s$
and $A\ge s+T$, take $(m,n)=(b-P,b)$, $\alpha=A$ and
$j_0=A+\gamma-T$. We can increase $\gamma$ into $[s,T]$, decreasing
$A$ by at most $T$, keeping a nonzero coefficient and leaving all
other degrees unchanged. Here we apply the pair argument afresh to
$g$, extracting the specified degrees only in the other columns.

The first time we need this operation with $A<s+T$, transfer from
$l$ to $i$ by taking $(m,n)=(b,b-P)$, $\alpha=B$, $\gamma=A$,
$j_0=A+P$. Indeed
\[
 A+2P-1\le2s+3P-3\le b-P+1\le B .
\]
The new $B$ lies between $A+P$ and $A+2P-1$ in terms of the old $A$.
One transfer suffices, since even after reserving $T$ for each of
the $s-2$ columns, the degree left for $i$ is at least
\[
  2b-2P+1-(2s+3P-3)-(s-2)T=s+s(s-P)-4P+1\ge s.
\]
Thus some nonzero coefficient has all degrees at least $s$.
Differentiating in this direction $s$ times in each column preserves
it without mixing it with any other coefficient, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lem:cubic}]
Fix $v_j=w$, write $S$ for the remaining indices and $f_w$ for the
restriction of a kernel element. Write $L_i$ for the symbol of the
derivative in column $i$, $X_i=L_i(x)$ and $H_i=L_i(w)$. For $k\in S$
put $I=S\setminus\{k\}$. The polynomial $\prod_{i\in I}D_{x,v_i}^s f$
has degree difference $s-d$ in $v_j,x$. By \eqref{eq:critical} the
reverse polarization of order $d$ kills it. Taking the coefficient
of $t^d$ after $x\mapsto x+tw$ and cancelling
$\prod_{i\in I}X_i^{s-d}$ gives the annihilator
\[
 G_I(x)=\sum_{|\alpha|=d}\prod_{i\in I}
             \binom s{\alpha_i}H_i^{\alpha_i}X_i^{d-\alpha_i}.
\]
Cancellation is valid successively, since
$b-d\ge d(s-2)+(s-1)(s-d)$. Write $J_w$ for the ideal generated
by all the $x$-coefficients of these symbols.

\emph{Differences.} In separate variables $z_i$, set
$A_k(t)=\prod_{i\ne k}(1+t z_i)^s$ over $S$, and let $J$ be generated
by their coefficients of orders $\ge d$. In the quotient $(z_i-z_l)^P=0$.
Indeed $B_k(u)=(1-z_lu)^{d-1}A_k(u/(1-z_lu))$ has degree at most $d-1$.
Writing $\eta=z_i-z_l$ gives $B_i(u)(1+\eta u)^s=B_l(u)$.
For $q=d,\ldots,2d-1$ we obtain
\[
 \sum_{v=0}^{d-1}\binom{s}{q-v}\eta^{P-v}[u^v]B_i(u)=0.
\]
The binomial matrix has positive determinant. It counts disjoint
paths from $(0,v)$ to $(s,d+v)$ with steps $(1,0),(1,1)$, by cancellation
at the first intersection. Only the order-preserving matching survives,
and all paths may rise on the first $d$ steps. The first unknown is
$\eta^P$, proving the assertion.

Substitute $z_i=H_i/X_i$. The series
\[
 \frac{G_I(x+t w)}{\prod_{i\in I} X_i^d}
 =\prod_{i\in I}(1+t z_i)^{d-s}\frac{A_k^{(d)}(t)}{d!}
 =\sum_{|\alpha|=d}\prod_{i\in I}
       \binom s{\alpha_i} z_i^{\alpha_i}(1+t z_i)^{d-\alpha_i}
\]
has coefficients generating $J$ before substitution, by the unit
series in the middle expression. Each variable has degree at most $d$
in every coefficient. The multipliers expressing $\eta^P$ can be taken
homogeneous of degrees at most $P-d$. Clearing denominators gives
\[
 (H_i X_l-H_l X_i)^P\prod_{h\in S\setminus\{i,l\}}X_h^P\in J_w[x].
\]
Since $b\ge(s-1)P$, cancellation gives $(H_iX_l-H_lX_i)^P f_w=0$.

\emph{Single shears.} Take $w$ as the last basis vector and write
$v_i=Y_i+t_iw$. In the Cauchy decomposition for columns $i,l$, type
$(2b-q,q)$ lies in the $q$th power of the ideal of two-row minors,
as is seen on its highest vector. If $q\ge P$, its part with total
last-row degree at least $P$ belongs to the $P$th power of the ideal
of minors involving the last row. Indeed expand all but $P$ minors.
For each remaining minor $[u,v]$ missing that row, use a free last-row
coordinate and the identity $t_i[u,v]=Y_{i,u}[t,v]-Y_{i,v}[t,u]$
or its counterpart for $l$. By polarization in $x$, the annihilator
just proved kills $f_w$ by every product of $P$ such minor derivatives.
In the Fischer inner product, differentiation is adjoint to
multiplication. The pair types and the last-row degrees give orthogonal
decompositions by unitarity. Consequently all these parts vanish.

Thus $g=H_i^P f_w$ has only second parts $<P$ for every pair $i,l$,
by Pieri's rule on the remaining types. Equation~\eqref{eq:omitted}
omitting $j$ still holds on $g$. Lemma~\ref{lem:star} gives $g=0$.
Interchanging donor and receiver shows that in
$v_j=t u+\sum_{i\ne j}c_i v_i$ each $c_i$ has degree at most $P-1$.
The order in $t$ is at least $b-s(P-1)$ at a generic rank-$a-1$ matrix.
Irreducibility of the determinant gives $\det(M)^{b-s(P-1)}\mid f$.

\emph{Mixed shears.} In the basis ending in $w$ let
$C=(L_i(e_h))_{i\in S,1\le h\le s}$, $\delta=\det C$. The operators
\[
 E_i=X_i\sum_{h=1}^s(\operatorname{adj} C)_{hi}\partial_{x_h}
\]
preserve $J_w[x]$ and act on $X^\beta$ by $\delta\beta_i$. For any
$|\alpha|=d$ omit a $k$ outside its support. Apply
$\prod_{i\in I}\prod_{h=0}^{\alpha_i-1}((d-h)\delta-E_i)$ to $G_I$.
Only $\alpha$ survives, so
$\delta^d H^\alpha\prod_{i\in I}X_i^{d-\alpha_i}\in J_w[x]$.
Cancel the $X$ factors using $b-2d\ge d(s-2)$. Now
$H^\alpha f_w$ is killed by $\det(\partial_Y)^d$ and divisible by
$\det(Y)^d$, since $b-s(P-1)\ge d$. Adjointness gives $H^\alpha f_w=0$.

In a PBW basis for the column action put the operators increasing
column $j$ last, so they act first. At most $d-1$ can act, and the
others preserve or decrease this degree. The generated module therefore
has column degree at most $b+d-1$. By Cauchy decomposition each type
$\lambda$ attains column degree $\lambda_1$. Conversely the output in
\eqref{eq:omitted} has $x$-degree $s^2$, so Pieri requires $\lambda_1\ge s^2$.
\end{proof}

\subsection{Rectangles and complementary quadrics}

Fix $V=\C^a$ and let $M$ have columns $L_1,\ldots,L_a\in V^*$ in
the dual basis. In these coordinates $\mu_{a,c}$ pulls back
degree-$c$ polynomials on $\Sym^a V^*$ along
$M\mapsto F_M=L_1\cdots L_a$. Indeed, the pullback on linear
functions is the identification $\Sym^a V=A_{a,1}$, and both maps
extend by multiplication. For even $c$, $\det(M)^c$ spans the
rectangular line in $A_{a,c}$: any polynomial with its transformation
law is determined on invertible matrices by its value at the identity.
Write $\mathcal R_a$ for the even $c\ge0$ for which this power lies in
$\im\mu_{a,c}$. The pullback description shows that $\mathcal R_a$ is closed
under addition.

\begin{lemma}\label{lem:prime}
Let $p$ be an odd prime and $c=p-1\ge a$. Then $\im\mu_{a,c}$ contains
the component of weight $(c^a)$ in $A_{a,c}$.
\end{lemma}
\begin{proof}
Use $a$ variables. Let $\Phi$ be the symmetric $a$-linear functional
on forms of degree $c$ determined by
$\Phi(L_1^c,\ldots,L_a^c)=\det(L_1,\ldots,L_a)^c$ in a chosen basis.
Polarization uses only denominators prime to $p$. In the truncated ring
$\mathbb F_p[X_1,\ldots,X_a]/(X_1^p,\ldots,X_a^p)$ the highest degree
line spanned by $\prod X_i^c$ transforms by $\det^c$: diagonal matrices
have this weight and transvections fix the top monomial. The identity
holds over the algebraic closure, hence as a polynomial identity in
matrix entries. Taking the top coefficient of $\prod_i L_i^c$ and
polarizing in each row gives
\[
 \Phi(F_1,\ldots,F_a)\equiv [X_1^c\cdots X_a^c]\prod_i F_i \pmod p .
\]
This is the determinant-power coefficient congruence underlying
Glynn's theorem; see also \cite{Itoh}.
For $F=\prod_{j=1}^c(\sum_i t_{ji}X_i)$ the indicated coefficient
of $F^a$ is a nonzero polynomial in the $t_{ji}$. Allocate $a$ places
in each of $c$ rows to $a$ columns of total $c$ each. Distinct allocations
give distinct parameter monomials and each row multinomial is a unit
since $a<p$. Thus $\Phi$ has a nonzero evaluation on the split diagonal
in characteristic zero. Since $\Phi$ spans the dual rectangular line,
complete reducibility gives the claimed image component.
\end{proof}

For the adjacent degree put $n=p+1$ with $p$ an odd prime. Drisko's theorem gives a
nonzero difference between the numbers of even and odd Latin squares
of order $n$ \cite[Theorem 9]{Drisko}. By the square criterion of
Kumar and Landsberg \cite[Theorem 1.9]{KumarLandsberg}, the square
Foulkes--Howe map is nonzero on $(n^n)$. Transposing on this
multiplicity-one component gives $n\in \mathcal R_n$. Thus some homogeneous
degree-$n$ polynomial $J$ on $n$-ary $n$-forms satisfies
$J(F_M)=\det(M)^n$ for every $n$-by-$n$ matrix $M$.

To restrict to height $a\le n$, as observed after Conjecture 1.6 of
\cite{KumarLandsberg},
send an $a$-ary $a$-form $F$ to the $n$-ary
$n$-form $F x_{a+1}\cdots x_n$. Composing $J$ with this linear
map gives a polynomial of the same degree. On $F_M$ for $a$ columns
its value is $\det(\operatorname{diag}(M,I_{n-a}))^n=\det(M)^n$.
Consequently $p+1\in \mathcal R_a$ whenever $a\le p+1$.
Lemma~\ref{lem:prime} gives $p-1\in \mathcal R_a$ whenever $a\le p-1$.

For the rest of the construction write $W=V^*$, $u_i\in W$ for the
columns of an invertible $M$, and $w_i$ for the dual basis of $W^*$.
Put $D=\det M$, $F=\prod_i u_i$, $G=\prod_i w_i$, and $L=b+2$.
The portion of $A_{a,b}$ with $\lambda_1\le L$ is spanned by functions
\begin{equation}\label{eq:dual-frame}
                       D^L H(w_1,\ldots,w_a).
\end{equation}
Here $H$ has degree two in each argument and permuting its arguments
multiplies its value by $\operatorname{sgn}^L$. Indeed, on matrix
coefficients $M\mapsto M^{-T}$ followed by twisting by $\det^L$
takes a shape $\nu$ to $(L-\nu_a,\ldots,L-\nu_1)$, and the column
degrees change from $2$ to $L-2$. Applying the same operation twice
recovers the original function. For shapes in the rectangle these
functions extend polynomially to all matrices. We will represent
\eqref{eq:dual-frame} by polynomials in the coefficients of $F$.

For positive $e\in\mathcal R_a$, choose a degree-$e$ relative invariant
$J$ with $J(F)=D^e$, by projecting a preimage to the determinant
character. At $F_0=e_1\cdots e_a$ the determinant-one diagonal torus
forces its gradient into the line spanned by $e_1^*\cdots e_a^*$.
Euler's identity $dJ_{F_0}(F_0)=e$ fixes a nonzero multiple. Equivariance
therefore realizes $D^eG$ in coefficient degree $e-1$.
Define tensors with $r$ inputs and $r$ outputs by
\[
             A_r=\sum_i u_i^{\otimes r}\otimes w_i^{\otimes r},
             \qquad K=A_2 .
\]
In coefficient degree $e$ we can realize $D^e K$ and $D^e A_3$.
To see this, contract $a-r$ indices of $F$ against $D^eG$, for $r=2,3$.
On $\Sym^r W$ the resulting operator, after division by a fixed
nonzero constant, is $D^e P_r$, where $P_r$ keeps precisely the
monomials with distinct labels. Indeed the $a-r$ contracted labels
are distinct and pair in every order. On $\Sym^2 W$ we have $K=I-P_2$.
On $\Sym^3 W$ a count of equal pairs gives
\[
                  2A_3=P_3-I+K_{12}+K_{13}+K_{23},
\]
where each $K_{ij}$ tests equality on two tensor positions. Precompose
with symmetrization to get the stated tensors on ordered inputs.

\begin{lemma}[Even width]\label{lem:even-cover}
Suppose $L$ is even and $a\ge4$ is even. If each of $L,L-2$ is a
sum of at least $a/2$ positive degrees in $\mathcal R_a$, then every
component of \eqref{eq:dual-frame} is in the canonical image.
\end{lemma}
\begin{proof}
The complementary space $\Sym^a(\Sym^2 W)$ is multiplicity-free, with
shapes $2\alpha$ for $\alpha\vdash a$ (the symmetric-matrix identity
$\prod_{i\le j}(1-x_ix_j)^{-1}=\sum_\alpha s_{2\alpha}(x)$).
Put $h=\ell(\alpha)$. We give constructions using respectively
$\max(2,h)$ terms of $L$ and $a-h$ terms of $L-2$.

For the first take $t=\max(2,h)$ copies of $G$ with independent
arguments $Z_1,\ldots,Z_t\in W$. Apply
$F(\sum_j\partial_{Z_j})^{t-2}$ to $\prod_j G(Z_j)$, with $F$
acting as a constant-coefficient differential operator. For each $i$
only the derivatives in direction $u_i$ can hit $w_i$. The surviving
two factors at label $i$ sum to $(t-2)!\,Q(w_i)$, where
$Q(\xi)=\sum_{j<l}\xi(Z_j)\xi(Z_l)$. The quadratic form in $t$
coordinates defining this expression is nondegenerate, so $Q$ ranges
over quadrics of rank at most $t$. Their $a$th powers span
$\Sym^a(\Sym^2 U)$ for every $t$-dimensional $U\subset W$.
They therefore detect $2\alpha$ whenever $h\le t$.
Attach one rectangular degree to each $G$ and use all other terms
of $L$ as scalars. The coefficient degree is $L-t+(t-2)=b$.

For the second construction split the $a$ labels into blocks of sizes
the column heights of $\alpha$. In each block form the minor of its
$w$-columns in the first rows, square the minors, take their product
and sum over assignments of distinct labels. This is a highest vector
of weight $2\alpha$: the flag minors have fundamental weights, and their
squared products have a positive sum on a generic real frame.
Replace one minor of size $h$ by the complementary minor in $M$, using
Jacobi's formula. Squaring contributes $D^{-2}$. Each of the remaining
$a-h$ labels now supplies two $u$'s and two $w$'s. Summing them
independently is a contraction of $K^{\otimes(a-h)}$: repeated labels
give zero in the complementary $u$-minor. The assignments of the
other $h$ labels contribute a factor $h!$. Realize the resulting
tensor with terms of $L-2$, using surplus terms as scalars. This
gives \eqref{eq:dual-frame} in degree $b$. If $h\le a/2$ the first
construction fits the budget; otherwise the second does.
\end{proof}

\subsection{Two diagonal projectors from one rectangle}

For odd $L$ the complement is $\bigwedge^a(\Sym^2 W)$. An evaluation
determinant uses one $K$ for each input quadric. Its alternating and
symmetric contractions allow us to realize two of these projectors
at the cost of one rectangular degree.

\begin{lemma}\label{lem:pair}
Let $a\ge6$ and $0<e\in\mathcal R_a$. Group the inputs and outputs
of $K\otimes K$ into the pairs $12,34$. Acting only on the four outputs,
put $\Pi=(1-(13))(1+(24))$. The tensor $D^e\Pi(K\otimes K)$ is a
homogeneous polynomial of degree $e$ in the coefficients of $F$.
\end{lemma}
\begin{proof}
At the standard frame let $T=d^2J_{F_0}$. On two basis monomials of
degree $a$ its value can be nonzero only when each label occurs twice
in total, by diagonal equivariance. If the first monomial contains
$r$ doubled labels, $r$ labels are absent and the others occur once.
Permutation symmetry makes the value a function $t_r$ of $r$ alone.
Homogeneity gives $t_0=d^2J_{F_0}(F_0,F_0)=e(e-1)$. To compute
$t_1$, set $F_{ij}=\prod_{n\notin\{i,j\}}u_n$ and replace
$u_i,u_j$ by $u_i+s u_j,u_j+t u_i$. Their product with $F_{ij}$ is
\[
 F(s,t)=F_0+s\,u_j^2 F_{ij}+t\,u_i^2 F_{ij}+stF_0 .
\]
The mixed Taylor coefficient of $J(F(s,t))$ has two contributions.
The linear differential on $stF_0$ gives $dJ_{F_0}(F_0)=e$.
The Hessian on $u_j^2 F_{ij},u_i^2 F_{ij}$ gives $t_1$, since the
first monomial doubles $j$ and omits $i$. On the other hand the
changed frame has determinant $1-st$, so
$[st]J(F(s,t))=[st](1-st)^e=-e$. Hence $t_1=-2e$.

Let $P$ average the $a^2$ swaps of one position from each of the two
groups of $a$, and let $N=a^2(I-P)$. On the coordinates just described,
\[
 (Nt)_r=4r^2(t_r-t_{r-1})+(a-2r)(a-2r-1)(t_r-t_{r+1}).
\]
A swap decreases $r$ when each group supplies a doubled label
($2r$ choices of position in each group). It increases $r$ when the
two positions carry distinct labels shared by both groups. The other
swaps preserve $r$. Set $d=a(a-1)$, $v=(a-2)(a-3)$ and $C=d+4+v$.
For any invariant tensor with coordinates $h_r$, the first two rows
are $(Nh)_0=d(h_0-h_1)$ and $(Nh)_1=4(h_1-h_0)+v(h_1-h_2)$.
Substituting them in the zeroth row of $(C-N)N$ yields
\[
                       ((C-N)Nh)_0=dv(h_0-h_2).
\]

To invert $C-N$, identify a separately symmetric tensor $S$ with
the biform $(x,y)\mapsto S(x^a,y^a)$ on $W\times W$, homogeneous of degree $a$
in each variable. Polarization recovers $S$ from this polynomial.
For $E=y\cdot\partial_x$ the Fischer adjoint is $E^*=x\cdot\partial_y$.
In $E^*E$ differentiation of the coefficient $y$ gives the Euler
operator $x\cdot\partial_x=aI$. Differentiation in both arguments
exchanges one of the $a$ positions in each group, giving $a^2P$.
Consequently
\[
 E^*E=aI+a^2P,\qquad C-N=(a-2)(a-5)I+E^*E.
\]
Since $a\ge6$, the scalar term is positive and $C-N$ is invertible.
Its inverse commutes with $\GL(W)$ and interchange of the two groups.
Define $S_F=(C-N)^{-1}d^2J_F$, a tensor polynomial of degree $e-2$.
If $s_r$ are its coordinates at $F_0$, then $(C-N)s=t$. Applying
the zeroth-row identity to $h=s$ and commuting $N$ with $C-N$ gives
\[
 dv(s_0-s_2)=((C-N)Ns)_0=(Nt)_0=d(t_0-t_1).
\]
In particular,
\begin{equation}\label{eq:hessian-gap}
                    s_0-s_2=e(e+1)/v .
\end{equation}

From each of two copies of $F$ split off two ordered output factors.
Multiply the remaining factors by the input quadrics $Q_1,Q_2$ and
apply $S_F$ to this pair of $a$-forms. Up to the normalization
$a(a-1)$ for each split, the resulting degree-$e$ tensor $B$ at $F_0$ is
\[
 B(Q_1,Q_2)=\sum_{i\ne j,\ k\ne l}
 u_i\otimes u_j\otimes u_k\otimes u_l\,
 S_{F_0}(F_{ij}Q_1,F_{kl}Q_2).
\]
It obeys $B(gF_0)=\det(g)^e\,g\cdot B(F_0)$. We determine its
required component at the standard frame.

Index a tensor entry by four upper and four lower labels, symmetrizing
each lower pair to form a quadric. Diagonal equivariance requires each
label to occur equally often above and below. For a set partition
$\pi$ into blocks balanced in this sense, let $I_\pi$ impose equality
of labels within each block, leaving labels in different blocks free.
These indicators are a basis for the balanced, permutation-invariant
entries: there are at most four blocks and inversion by refinement
recovers their coefficients. A block with one upper and one lower
position supplies an identity tensor. If such a block occurs, at most
one other block can have size greater than one on each side. Thus
$D^e I_\pi$ is supplied by a scalar rectangle, $D^eK$ or $D^eA_3$,
with identity factors and permutations of positions.

The remaining upper block sizes are $4$ and $2+2$. Alternation kills
the first. In the second case each block must contain one alternating
and one symmetric output. If both input pairs meet both blocks,
interchanging the two entries of each input pair exchanges the block
assignments. The simultaneous interchange on the outputs has sign
$-1$, so this projection is zero. Otherwise each input pair is a block
on the lower side, and all output assignments agree up to sign after
projection. The surviving direction is $\Pi(K\otimes K)$.

To extract its coefficient take $\pi$ with upper and lower $12$ in
one block and upper and lower $34$ in the other. Its coefficient in
$\Pi(K\otimes K)$ is one. Either block has two proper balanced
refinements, the two matchings between its upper and lower positions.
Refinement inversion subtracts each matching once. Splitting both
blocks therefore has sign $(-1)^2=+1$, and there are $2\cdot2=4$
ways to choose the two matchings.

For $B$ in the original output order
any assignment leaving a block unsplit would extract two identical
factors from one $F$ and gives zero. Splitting both gives four entries
of value $s_0$, since the first quadric restores the labels removed
from the first $F$. With both output swaps the same refinements each
give $s_2$. With either single swap the first argument always has one
doubled and one missing label on every refinement; these contributions
cancel between the opposite signs. Refinement inversion thus gives
coefficient $4(s_0-s_2)$ in $\Pi B$. Subtract the terms having an
identity block, which were realized above. The tensor left is
$4(s_0-s_2)\Pi(K\otimes K)$ at the standard frame.
By \eqref{eq:hessian-gap} its scalar coefficient is $4e(e+1)/v\ne0$.
Dividing by this scalar and using equivariance yields the required
degree-$e$ realization on every frame.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
First let $a\ge9$, $s=a-1$, $b=s^2-3$ and $L=b+2=a(a-2)$.
Since $b-s\ge(s-1)^2$, the binary polarization gives
\eqref{eq:omitted}. By Theorem~\ref{lem:cubic}, it remains
to cover \eqref{eq:dual-frame}. For even $a$ we use
Lemma~\ref{lem:even-cover}. For odd $a$ take arbitrary
$Q_1,\ldots,Q_a\in\Sym^2 W$. Send the first output of each $K(Q_j)$
to a volume form $\varepsilon$ normalized in the standard basis and the
second output to the symmetric polarization of $G$. The volume form
selects the permutations of the labels, on each of which the
polarization of $G$ is $1/a!$. Thus this contraction is
\[
                       \frac{D}{a!}\det[Q_j(w_i)]_{i,j=1}^a .
\]
These evaluation determinants span the alternating complement. Pair
off $a-1$ of the $K$'s. In each pair $\Pi$ multiplies the contraction
by four. Lemma~\ref{lem:pair} now supplies two $K$'s per rectangular
degree. The last $K$ and $G$ each require one more. It suffices to
write $L-1$ as a sum of at least $(a+3)/2$ positive degrees in
$\mathcal R_a$. Surplus terms contribute scalar rectangles. The
factor $D$ in the determinant brings the twist to $L$, and the
gradient for $G$ brings the coefficient degree to $L-2=b$.

For $a\ge26$ take a prime $a<p<6a/5$ by Nagura's theorem \cite{Nagura}.
Let $c=L,L-2$ for even $a$, and $c=L-1$ for odd $a$. Write
$c/2=qm+r$, where $m=(p-1)/2$ and $0\le r<m$. As
$m(m-1)<9a^2/25\le c/2$, we have $r\le q$, so
\[
                        c=(q-r)(p-1)+r(p+1).
\]
Both summands are available rectangular degrees. For even $a$,
$(a/2)(p-1)\le L-2$ gives $q\ge a/2$. For odd $a$,
$(a+3)(p-1)/2<3a(a+3)/5\le L-1$ gives $q\ge(a+3)/2$.
For $9\le a\le25$ the same division works with the least prime
strictly greater than $a$. Grouped by $a$ in ascending order,
these primes are $11,11,13,13,17,17,17,17,19,19,23,23,23,23,29,29,29$;
direct substitution gives the same inequalities on $q,r$. This
proves surjectivity at $b=s^2-3$ in the square model. Functoriality
gives all dimensions and McKay's theorem on the transpose gives
every larger $b$ \cite[Theorem 1.3]{Ikenmeyer}.

For $a=1,2$ the square bound suffices. At $(3,3)$ the binary
polarization above gives \eqref{eq:omitted} with $s=2$;
Lemma~\ref{lem:shear}, which follows from \eqref{eq:critical} and
lower-order surjectivity, applies with the identity map in order one.
Its odd-degree conclusion gives $f=0$. At orders four and five use the canonical
seeds $(4,4)$ and $(5,6)$ and McKay propagation \cite{CIM}.
For $a=6,7,8$ the boundary degrees are $22,33,46$.
Proposition~\ref{prop:chain} gives the stronger thresholds $16,23,31$:
the transfer starts with Sra's bound at $(4,9)$ and uses the first three
seed memberships of Verification~\ref{ver:seeds}. The independent
small-order proof used in Lean is described in Appendix~\ref{sec:reproduce}.
\end{proof}

\section{Interpolation on frames}\label{sec:frames}
For larger $d$, the complement has degree $c=d-1$ in each label.
We construct preimages simultaneously for all complementary shapes.
The device that separates the labels is a product of split binary
forms with independent parameters. A perfect pairing in a truncated
polynomial ring lets each parameter prescribe a different row.

\begin{proposition}\label{prop:frames}
Let $L=b+c$, $p>a$ an odd prime, $e=p-1$. Choose $c<l<a$ with
$c>0$, $l\equiv L\pmod2$, and set $C=c+l<e$, $h=\lfloor ac/l\rfloor$.
Suppose positive integers $m_*,u$ satisfy
\[
 h+\lfloor(c-1)/m_*\rfloor\le u\le a-1,\qquad
 um_*\ge2c,\qquad u(e-C-m_*)\ge e .
\]
Put $t=u+1+\lceil(a-1-u)C/e\rceil$.
If $L-l-et\in\mathcal R_a$, then $\mu_{a,b}$ is onto on every
component with $\lambda_1\le L$.
\end{proposition}

\subsection{A pairing in prime characteristic}
Work over $K=\overline{\mathbb F}_p$. Choose $m_*\le m_i\le e-C$
for $1\le i\le u$ so that $M_0=\sum m_i\equiv2c\pmod p$.
The possible totals contain $p$ consecutive integers and $M_0\ge2c$.
Set
\[
 R=K[y_1,\ldots,y_u]/(y_i^{m_i+1}),\qquad
 B=[v^{2c}]\prod_{i=1}^u\left(\sum_{q=0}^{m_i}y_i^q v^{m_i-q}/q!\right).
\]
The form $[y^m]Bfg$ on $R_c$ is perfect. To prove this, first take
the same quotient over $\mathbb Q$. Multiplication by $\sum y_i$
and the operator $F_0y^\beta=\sum_i\beta_i(m_i-\beta_i+1)y^{\beta-\varepsilon_i}$
are the raising and lowering operators $E,F_0$ of a tensor product of
$\mathfrak{sl}_2$ modules. With $D_0=M_0-2c$, multiplication by $B$
is $E^{(D_0)}=E^{D_0}/D_0!$. Its entries are $p$-integral by the
displayed formula, and $F_0^{(D_0)}$ is integral by the single-variable
divided-power formula $\binom{\beta_i}q(m_i-\beta_i+q)!/(m_i-\beta_i)!$.
On the degree-$c$ vector of a string starting at $i\le c$, the eigenvalue
of $F_0^{(D_0)}E^{(D_0)}$ is
$\binom{M_0-c-i}{c-i}^2$, by applying the two divided powers to
$E^{(c-i)}$ of a lowest vector. Each is one modulo $p$ since $c-i<p$.
Reduction of the determinant gives an isomorphism $R_c\to R_{M_0-c}$,
and complementary monomials pair perfectly.

Choose linear forms $W_1,\ldots,W_h$ in $y$ whose coefficient matrix
has any $h$ columns independent. Substitution embeds their degree-$j$
polynomials in $R_j$ for $j\le c$. Dually the $j$-fold products of
columns with at most $m_i$ uses of column $i$ span the symmetric power.
Expand one factor at a time, since at most $\lfloor(c-1)/m_*\rfloor$
columns have been exhausted and $j!$ is invertible. A nonzero element
of $R_j$ can be multiplied into a nonzero element of $R_c$ by extending
any one surviving monomial. Hence
\begin{equation}\label{eq:pair-frame}
 K[y]_{2c-j}\times K[W]_j\longrightarrow K,\qquad
 (f,g)\mapsto [y^m]Bfg
\end{equation}
has zero right kernel.

\subsection{Prescribing the rows}
Write $r=c-l<0$, $Y=(y_1,\ldots,y_u,v,z_1,\ldots,z_{t-u-1})$.
With auxiliary variables $X$ and $Z=(Z_1,\ldots,Z_h)$ put
\[
 P(X,Z)=\sum_{|\gamma|\le c}\frac{Z^\gamma}{\gamma!}
 [Y_1^e\cdots Y_t^e]W(y)^\gamma\prod_{k=1}^{et-r}L_k(Y,X).
\]
The $L_k$ are linear forms. Each monomial has $\deg_Z-\deg_X=r$.
Take a product
\[
 \prod L_k=Q(Y)\prod_{i=1}^a(B_i(Y)^C+\eta_i A_i(y,X)^C),
\]
where $Q$ is a product of $et-2c-(a-1)C$ linear forms and each binomial
splits over the algebraic closure. Its constant term in $\eta$ gives
zero in $P$ since $r<0$. We claim that for suitable fixed $Q,B_i$,
each coefficient $P_i=[\eta_i]P$ spans the whole indicated row space
as $A_i$ varies independently.

Full rank is open, so we can choose a specialization for each $i$
separately. Of the other $a-1$ forms $B_j$, take $u$ equal to the
individual $y$ variables and the rest in the $z$ variables. Complete
the latter powers with linear factors from $Q$ to obtain a nonzero
coefficient of $\prod z_j^e$. This is possible since
$(t-u-1)e\ge(a-1-u)C$ and $C$th powers span all forms of degree $C<p$,
so one can first distribute the target monomial among these factors.
Use the remaining factors of $Q$ for
\[
 \prod_{j=1}^u y_j^{e-C-m_j}\ v^{e-2c}
        \prod_{j=1}^u\left(\sum_{q=0}^{m_j}y_j^qv^{m_j-q}/q!\right).
\]
Each binary form splits. Extracting the top $z,v$ powers from
$Q\prod_{j\ne i}B_j^C$ leaves a nonzero multiple of $y^{e-m}B$,
where the exponent is taken coordinatewise. For $X$-degree $j-r$
the remaining $y$-degree in $A_i^C$ is $2c-j$.
Equation~\eqref{eq:pair-frame} and the spanning property of $C$th
powers prove the claim.

\subsection{Lifting to characteristic zero}
Take covectors $X_1,\ldots,X_N$ on $W$ in $l$ groups, multilinear
and alternating within groups, and vectors $Z_1,\ldots,Z_h$ of
multidegrees $\beta_j\le e$ with $\sum\beta_j=N+ar$. Here $W=V^*$
as in Section~\ref{sec:boundary}, and $W_j$ still denotes a linear
combination. Write $X_{ki}=X_k(u_i)$ and $Z_{ji}=w_i(Z_j)$.
We realize $D^{et}$ times every simultaneous row-permutation invariant
in these coordinates with the prescribed degrees and alternations and
row difference $\deg_Z-\deg_X=r$. Each row has $X$-degree at most $l$,
hence $Z$-degree at most $c$.

Regard the $Y$ variables as auxiliary covectors. Form the tensor
\[
 \prod_{k=1}^{et-r} F(L_k(Y,X))\prod_{j=1}^h W_j(Y)(Z_j)^{\beta_j}.
\]
Extract degree $ae$ in each $Y$ and degree one in each $X$.
Use symmetrization with denominator $a!$ for each copy of $F$.
For each auxiliary covector, divide the $ae$ incident vector slots in
any fixed order into $a$ groups of $e$. Contract them with the
polarization of the $e$th power of the determinant, symmetric within
each group. Finally alternate within each group of $X$'s.
This defines coefficient polynomials of degree $et-r$ over the
$p$-local integers with determinant character $\det^{et}$.

By the top coefficient congruence of Lemma~\ref{lem:prime}, modulo
$p$ each contraction extracts degree $e$ in every coordinate of its
covector, independently of the grouping. At the standard frame the
result is therefore the prescribed multidegree and alternation of
\[
             \left(\prod_j\beta_j!\right)
             \prod_{i=1}^a P(X_{\bullet i},Z_{\bullet i}).
\]
Indeed expand each $W_j(Y)(Z_j)^{\beta_j}$ by rows and use
$F(L)=\prod_i L(u_i)$. The row truncation removes only terms killed
by alternation. Extracting $\eta_1\cdots\eta_a$ now sums every product
of the independently prescribed $P_i$ over row permutations, because
each constant term vanishes. Parameter coefficients belong to the span
of values over the infinite field. This also applies after splitting
the binomials, by specializing $\eta$ first. Row averaging and
alternation span the desired space since $a!$ and all group factorials
are units (groups larger than $a$ give zero).

The dimension of this space is unchanged in characteristic zero.
The finite group acts by signed permutations on monomials, with each
orbit contributing one dimension exactly when its stabilizer has
positive sign throughout. Thus a full-rank minor of the parameter
coefficient matrix lifts. Equivariance extends the result at the
standard frame to every invertible frame.

\begin{proof}[Proof of Proposition~\ref{prop:frames}]
Complement $\lambda$ in $(L^a)$ to get $\nu$ of size $ac$.
As in \eqref{eq:dual-frame}, the desired functions are $D^L$ times
polynomials in the $w_i$ of degree $c$ in each label and sign
$\operatorname{sgn}^L$. By Young symmetrization their highest vectors
are spanned by products of flag minors of heights $\nu'$, projected
to this label weight and sign. Replace the tallest $l$ columns by
complementary minors of $M$, each costing $D^{-1}$, padding by empty
minors $1=D^{-1}\det M$ when necessary. The remaining flag minors
use at most $H=\nu'_{l+1}$ vector arguments. Split any argument of
degree $>e$ into copies of degree at most $e$ and specialize them back
at the end. The number needed is at most
$H+(ac-lH)/e\le ac/l$.

Each complementary minor gives one alternating group of covectors.
Row permutation has sign $\operatorname{sgn}^{L-l}=1$, and the
difference in each row is $c-l$. The construction supplies $D^{et}$.
Multiply by the rectangular certificate of degree $L-l-et$. The total
coefficient degree is $et-r+L-l-et=b$, as required.
\end{proof}

\subsection{Choosing the degrees}
\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Let $s=a-1$. Theorem~\ref{thm:three} covers the explicit assertion
for $a\le27$. For each remaining assertion take the initial degree
$b=s^2-d$ in question. We have $b-s\ge(s-1)^2$, so \eqref{eq:omitted}
and Theorem~\ref{lem:cubic} leave only $\lambda_1\le L=s^2-1$.
Use Proposition~\ref{prop:frames} with $c=d-1$.
The remaining twist $x=L-l-et$ is even, and the ceiling in $t$ gives
\begin{equation}\label{eq:twist-budget}
 x\ge (a-u)(e-C)-a(e-a)-3a-2e .
\end{equation}
Indeed $L=a^2-2a$, $l<a$ and $et\le(u+2)e+(a-1-u)C$.

\paragraph{Filling the twist.}
Let $p<q$ be odd primes above $a$, $e=p-1$ and $\Delta=q-p$.
Write $x=ke+v$ with $0\le v<e$. We claim that
\begin{equation}\label{eq:two-prime}
             k\Delta\ge e,\qquad 2k\ge\Delta
             \quad\Longrightarrow\quad x\in\mathcal R_a .
\end{equation}
Write $v=j\Delta+2i$ with $0\le 2i<\Delta$, possible since both
$v$ and $\Delta$ are even. Then $i,j\le k$. In a sum of $k$ copies
of $e$, add $\Delta$ to any $j$ copies and two to any $i$ copies.
The two choices may overlap. All four resulting degrees $p\pm1,q\pm1$
belong to $\mathcal R_a$ by Section~\ref{sec:boundary}.
In particular, if $e\le2\Delta^2$, every even $x\ge2e\Delta$ works.

\paragraph{Prime intervals.}
Write $\vartheta(y)=\sum_{p\le y}\log p$, summed over primes. We use
\begin{equation}\label{eq:theta}
     |\vartheta(y)-y|<\tfrac14\sqrt y\,\log^2 y\qquad(y\ge599).
\end{equation}
This is a weakened form of Schoenfeld's estimate
\cite[Theorem~10, (6.3)]{Schoenfeld} under the Riemann hypothesis.
For that hypothesis we use the Lean theorem
\texttt{riemannHypothesis} of \cite{GRH}. The formal proof of
\eqref{eq:theta} uses \path{Schoenfeld.thetaBound_of_RH} from
\cite{ThetaLean}.

\paragraph{The asymptotic bound.}
Take
\[
 w=4\sqrt a\,\log^2 a,\qquad D=32a^{3/4}\log a,\qquad
 d=\lfloor s/2-D\rfloor,\qquad z=\lfloor D/2\rfloor .
\]
For large $a$ we have $4w\le a$ and $4D\le a$.
For $a\le y\le3a$ the error in \eqref{eq:theta} is less than $w/2$,
since $\sqrt y\le2\sqrt a$ and $\log y\le2\log a$.
Thus $\vartheta(n+w)>\vartheta(n)$ for $a\le n\le2a$.
Take a prime $p$ in $(a,a+w]$, then a prime $q$ in $(n,n+w]$
at $n=p+\lfloor w\rfloor+1\le2a$. We have
\[
 a\le e\le2a,\qquad w\le\Delta\le 2w+1,\qquad
 e-a+4\Delta\le16w .
\]
In particular $e\le2\Delta^2$. Since $D^2=256aw$ and $D\le3z$,
for large $a$ we have
\begin{equation}\label{eq:prime-cost}
      a(e-a+4\Delta+13)\le a(16w+13)\le z^2 .
\end{equation}

Choose $l\in[a/2,a/2+2)$ of parity $L$, and put $m_*=z$, $u=a-z$.
The inequality $2c+4z+3\le a$ gives $c<l<a$ and $C\le a-2z$.
Also $h\le2c$ and $\lfloor(c-1)/z\rfloor\le z$ by
\eqref{eq:prime-cost}, so their sum is at most $u$.
Since $u\ge a/2$ and $z\ge4$, we have $uz\ge2a\ge\max(2c,e)$,
and $e-C-z\ge z$. Finally, by \eqref{eq:twist-budget}
and \eqref{eq:prime-cost},
\[
       x\ge2z^2-a(e-a+7)\ge z^2\ge 2e\Delta .
\]
This supplies the twist by \eqref{eq:two-prime} and verifies
all hypotheses of Proposition~\ref{prop:frames}.

\paragraph{The explicit bound.}
Take $d=\lfloor s/3\rfloor-5$. For $28\le a<7500$ the following
Python check uses at most two rectangular degrees for the remainder.
\par\smallskip
\noindent\begin{minipage}{\linewidth}\footnotesize
\begin{verbatim}
from math import isqrt
def prime(n):
    return n >= 2 and all(n % j for j in range(2, isqrt(n)+1))
for a in range(28, 7500):
    c, L = (a-1)//3 - 6, a*(a-2)
    e = next(j for j in range(a, 2*a) if prime(j+1))
    l = (a-1)//2
    l += (a-l) % 2
    C, h, m = c+l, a*c//l, a//6
    u = h+1
    assert c < l < a and (l-L) % 2 == 0 and C < e
    assert h + (c-1)//m <= u <= a-1 and u*m >= 2*c and u*(e-C-m) >= e
    x = L - l - e*(u + 1 + ((a-1-u)*C + e-1)//e)
    def rect(j):
        return j >= a and j % 2 == 0 and (prime(j+1) or prime(j-1))
    assert rect(x) or any(rect(j) and rect(x-j) for j in range(a, x//2+1))
n = 7500
while n < 10**8:
    n = next(p for p in range(26*n//25, n, -1) if prime(p))
\end{verbatim}
\end{minipage}
\par\smallskip\noindent
The last loop proves that $(n,1.04n]$ contains a prime for every
integer $7500\le n<10^8$. At each step the chosen prime $p$
covers all integers from the current $n$ through $p-1$.
For $y\ge10^8$, the decreasing function $\log^2 y/\sqrt y$ is
less than $0.04$. Thus \eqref{eq:theta} gives
$\vartheta(1.04y)>\vartheta(y)$.

For $a\ge7500$, choose primes $p$ in $(a,1.04a]$ and $q$ in
$(p+48,1.04(p+48)]$. Thus $a\le e\le1.04a$ and
$48<\Delta\le0.05a$. Take $l$ as in the asymptotic construction,
$m_*=\lfloor a/6\rfloor$ and $u=2c+1$. Since
$a/3-7\le c\le a/3-19/3$, we have
\[
   0.65a\le u\le 2a/3,\qquad C\le5a/6-4,\qquad c<2m_* .
\]
Thus $h+\lfloor(c-1)/m_*\rfloor\le 2c+1$, $um_*\ge2c$ and
$u(e-C-m_*)\ge4u\ge e$. Using $e-C\ge(e-a)+a/6$ in \eqref{eq:twist-budget} gives
\[
 x\ge a^2/18-u(e-a)-3a-2e
   \ge (1/18-0.08/3)a^2-5.08a>0.028a^2 .
\]
Consequently $k=\lfloor x/e\rfloor\ge0.026a$, so $k\Delta\ge e$
and $2k\ge\Delta$. Equation~\eqref{eq:two-prime} finishes the
construction. McKay propagation gives all subsequent degrees.
\end{proof}

\section{Transferring a marked tensor to arbitrary dimension}\label{sec:transfer}
The transfers in this section encounter a first-order kernel when a
polarization round falls one degree short of injectivity.

\begin{lemma}[Column additions at the critical degree]\label{lem:shear}
Let $s,n\ge2$ and $d=sn-1$. Suppose $f$ is symmetric in $s$ vector
variables, homogeneous of degree $d$ in each, and
$\prod_{i=1}^sD_{x,v_i}^{\,n}f=0$ with $x$ an auxiliary vector.
If $\mu_{s-1,d}$ is surjective, $f$ is invariant under
$v_i\mapsto v_i+c v_j$ for $i\ne j$ in these $s$ slots.
Additional fixed variables are allowed. If $d$ is odd then $f=0$.
\end{lemma}
\begin{proof}
Fix $j$, set $I=\{1,\ldots,s\}\setminus\{j\}$, $m=s-1$, and write
$D_i=D_{x,v_i}$ and $E_j=E_{v_j,x}$. Apply \eqref{eq:critical} with reverse exponent one to
$H=\prod_{i\in I}D_i^n f$. Its degree difference is $d-mn=n-1$.
Since $[E_j,D_i]=v_j\cdot\partial_{v_i}$ commutes with all $D_i$ in
$I$, and $E_j f=0$, we get
\[
 0=E_jH=n\Big(\prod_{i\in I}D_i^{n-1}\Big)
                  E_j\Big(\prod_{i\in I}D_i\Big)f .
\]
The inner expression has degree $m-1$ in $x$ and $d-1$ in each $v_i$
for $i\in I$. The outer operators are successively injective because
$d-1\ge m-1+m(n-1)$. Hence $E_j(\prod_{i\in I}D_i)f=0$.

Fix $w=v_j\ne0$, and set
$R_e=((\Sym^e V)^{\otimes m})^{S_m}$ and $z(x)=x^{\otimes m}\in R_1$.
The directional derivative in the argument $x$ is
\[
 (\partial_w z)(x)=\left.\frac{d}{dt}\right|_{t=0}(x+tw)^{\otimes m}
 =\sum_{\ell=1}^m x^{\otimes(\ell-1)}\otimes w\otimes x^{\otimes(m-\ell)} .
\]
Polarizing the $m$ residual powers gives a functional $\phi\in R_d^*$
satisfying
\[
       \phi((\partial_w z)(x)\,h)=0\qquad(x\in V,\ h\in R_{d-1}).
\]
Indeed the $m$ derivatives insert $x$ once in each slot, and $E_j$
replaces one of the insertions by $w$, summing over the slots. Choose
$V=\C w\oplus U$. The tensors $(\partial_w z)(x)$ span
$w\Sym^{m-1}V$, the positive $w$-degree subspace of $R_1$.
Surjectivity of $\mu_{m,d}$ says that products of $d$ elements of
$R_1$ span $R_d$. Every such product of homogeneous elements of positive
total $w$-degree has a factor in $w\Sym^{m-1}V$. Thus $\phi$ vanishes on
the whole positive-degree subspace. Adding $c w$ to any of the remaining
vectors preserves its value. For any two moving columns, three such
additions give
\[
 (u,v)\longmapsto (u,v-u)\longmapsto (v,v-u)\longmapsto(v,-u).
\]
Homogeneity in the last of the two columns contributes the sign
$(-1)^d$, and symmetry exchanges $v,u$ back to $u,v$. The value of
$f$ is therefore its own negative when $d$ is odd.
\end{proof}

In this section a seed is an explicitly specified vector in the image
of a low-degree $\mu$. Write $s$ for the number of unmarked slots.
With a single marked slot we have $a=s+1$. Let $k=p+q$ and $B=x^py^q$.
In a three-dimensional space with basis $x,y,t$, consider
\begin{equation}
 B^{\odot s}\odot x^u y^v t^{k-u-v}\ \in\ \im\mu_{a,k}.
 \label{eq:seed}
\end{equation}
Here $u,v\ge0$, $k-u-v\ge s$, and $p,q\ge1$. The number $k$ is the
inner degree at which we test membership; it can be much smaller
than the inner degree to which the test applies.

\begin{proposition}\label{prop:transfer}
Suppose \eqref{eq:seed} holds, $b\ge k$, and $\mu_{s,b-k}$ is
surjective. Assume $b\ge sp+u$ if $u>0$, and $b-u\ge sq+v$ if $v>0$.
Then $\mu_{a,b}$ is surjective provided that
\begin{equation}
               b\ge sp,\qquad b-p\ge sq .\label{eq:twobounds}
\end{equation}
At $b=sp-1$ the first inequality may be dropped if $s,p\ge2$ and
$\mu_{s-1,b}$ is surjective: the only possible cokernel is rectangular,
and it vanishes for odd $b$. At $b-p=sq-1$ the second inequality may
be dropped if $s,q\ge2$, $b-p$ is odd and $\mu_{s-1,b-p}$ is surjective.
\end{proposition}
\begin{proof}
Let $T$ annihilate the split diagonals in inner degree $b$. Substitute
any three vectors for $x,y,t$ in \eqref{eq:seed} and multiply every slot
by the same product $Q$ of $b-k$ linear forms. This preserves membership
in the canonical image by \eqref{eq:span}. Thus
$T(\rep{(BQ)}{s},x^uy^v t^{k-u-v}Q)=0$.
To remove $Q$ from the marked slot, consider instead the expression
with last argument $x^u y^v t^{b-u-v}$ and with the same $s$ background
arguments $BQ$. Transfer one $t$ to each of the $b-k$ factor variables
of $Q$. Just before each transfer, the receiving variable occurs once
in each background slot and has degree $s$. The donor has degree at
least $k-u-v+1>s$. Each transfer is injective, and after all transfers
we have a nonzero scalar multiple of the vanishing expression above.
The expression with last argument $x^u y^v t^{b-u-v}$ therefore vanishes.
Starting with $t^b$, the transfers $D_{x,t}^u,D_{y,t}^v$ into the
background variables are likewise injective by the hypotheses on $u,v$.
Canceling them gives $T(\rep{(BQ)}{s},t^b)=0$.

Apply \eqref{eq:span} at order $s$ to make the $Q$'s independent,
then substitute $v_i^{b-k}$ for the $i$th copy. With
$f=T(v_1^b,\ldots,v_s^b,t^b)$ the result is
\[
   \Big(\prod_iD_{y,v_i}^{q}\Big)\Big(\prod_i D_{x,v_i}^{p}\Big) f=0 .
\]
In the first round the least available degree difference is
$b-(s-1)p$, and in the second it is $b-p-(s-1)q$. Under
\eqref{eq:twobounds} both rounds are injective. At the first critical
degree we cancel the second round and apply Lemma~\ref{lem:shear} to
the first. Symmetry in all $a$ arguments gives every column addition
on the square model. Hence $f$ is right $\SL_a$-invariant and
its equal column degrees give $f(M)=f(I)\det(M)^b$. At the second
critical degree fix $x,t$ after applying the first round.
The result is symmetric in the $s$ moving slots, each of odd degree
$b-p$. Lemma~\ref{lem:shear} kills this polynomial. The first round
is still injective.
\end{proof}

The initial step in the induction uses two marked slots. For $a=s+2$
use four variables and assume
\[
 B^{\odot s}\odot y^c t^{k-c}\odot y^c z^{k-c}\in\im\mu_{a,k},
 \qquad k-c\ge s+1 .
\]
If $\mu_{s,b-k}$ is onto, $b\ge k$ and
$b\ge\max\{sp,p+sq,sq+2c\}$, then $\mu_{a,b}$ is onto.
Indeed start with $T(\rep{(BQ)}{s},t^b,z^b)$ and insert $c$ copies of
$y$ in each of the last two slots. The largest preceding $y$-degree is
$sq+c$. Insert $Q$ in each marked slot in turn. A receiving factor
variable has degree $s$ or $s+1$, and the donor has degree at least
$k-c+1$. Every operator is injective; the seed kills the final value.
Use the lower-order surjection and the same two background rounds as
in Proposition~\ref{prop:transfer}.

\begin{table}[ht]
\centering
\caption{Low-degree vectors and the first resulting surjections.
The $s$ unmarked slots are all $x^py^q$.}\label{tab:chain}
\begin{tabular}{rrrrll}
\toprule
$a$ & $s$ & $(p,q)$ & $b$ & marked slots & lower-order input $(s,b-k)$\\
\midrule
6 & 4 & $(4,3)$ & 16 & $y^2t^5,\ y^2z^5$ & $(4,9)$\\
7 & 6 & $(4,3)$ & 23 & $t^7$              & $(6,16)$\\
8 & 7 & $(4,4)$ & 31 & $xt^7$             & $(7,23)$\\
9 & 8 & $(5,4)$ & 40 & $yt^8$             & $(8,31)$\\
10& 9 & $(5,5)$ & 50 & $xt^9$             & $(9,40)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:chain}
The five image memberships in Table~\ref{tab:chain} imply all the
canonical assertions in Theorem~\ref{thm:fixed}.
\end{proposition}
\begin{proof}
For order six the three bounds in the double-marked argument are all
16, and $(4,9)$ is at Sra's square bound. At seven the first round is
critical at $23=6\cdot4-1$; the second needs $23\ge4+6\cdot3$, and
$(5,23)$ is above the square bound. At eight we release the marked
$x$ since $31\ge7\cdot4+1$. The critical round is now the second,
of odd degree $31-4=7\cdot4-1$, with $(6,27)$ above the square bound.
For nine we release $y$ since $40\ge8\cdot4+1$; the two regular
bounds are $40$ and $37$. Each surjective seed propagates to all later
degrees by McKay's theorem, applied to the transpose
\cite[Theorem 1.3]{Ikenmeyer}.

For ten the fifth seed is $(x^5y^5)^{\odot9}\odot xt^9$ at $(10,10)$.
At $b=50$ the lower-order input is $(9,40)$. The marked $x$ can be released since
$50\ge9\cdot5+1$. The two background rounds require $50\ge9\cdot5$
and $50-5\ge9\cdot5$, respectively. Proposition~\ref{prop:transfer}
gives surjectivity in degree $50$, and McKay propagation gives it
in every subsequent degree.
\end{proof}

\subsection{Choosing the background, marks and polarization order}
Table~\ref{tab:chain} uses one or two marked slots and two repeated
background letters. To choose their exponents, one needs to know how
much degree each transfer has already spent on its donor and supplied
to its receiver. The following criterion makes this calculation for
any number of marks and background letters. It recovers the ordinary
bounds of Proposition~\ref{prop:transfer} and the double-marked step;
the critical cases still use Lemma~\ref{lem:shear}.

\begin{proposition}\label{prop:schedule}
Let $a=s+h$, with $s,h\ge1$, and let all exponents be nonnegative
integers with $k=\sum_\ell p_\ell\ge1$. In independent variables
$x_1,\ldots,x_m,t_1,\ldots,t_h$ let $B=\prod_\ell x_\ell^{p_\ell}$,
and let $U_j=\sum_\ell u_{j\ell}\le k$. Suppose that
\[
 B^{\odot s}\odot\mathop{\bigodot}_{j=1}^h
       \left(t_j^{\,k-U_j}\prod_{\ell=1}^m x_\ell^{u_{j\ell}}\right)
       \in\im\mu_{a,k}.
\]
Choose an order for the positive entries $u_{j\ell}$. Immediately before
each entry, let $R_j$ and $C_\ell$ be the sums already visited in its row
and column. Order the marks and the background letters separately,
relabeling them in those orders. If $b\ge k$, $\mu_{s,b-k}$ is onto and
\begin{align}
 b &\ge R_j+s p_\ell+C_\ell+u_{j\ell}
              &&\text{at every positive entry},\label{eq:markschedule}\\
 k-U_j &\ge s+j-1 &&(1\le j\le h,\ b>k),\label{eq:releaseschedule}\\
 b &\ge \sum_{v<\ell}p_v+s p_\ell &&(1\le\ell\le m),\label{eq:backgroundschedule}
\end{align}
then $\mu_{a,b}$ is onto.
\end{proposition}
\begin{proof}
Write $Q$ for a product of $b-k$ independent linear factors. For an
annihilator $T$ in degree $b$, start with
$T(\rep{(BQ)}{s},t_1^b,\ldots,t_h^b)$. Transfer $u_{j\ell}$ powers
from $t_j$ to $x_\ell$ in the chosen order. The donor has degree
$b-R_j$ and the receiver degree $s p_\ell+C_\ell$, giving precisely
\eqref{eq:markschedule}. Next insert one copy of $Q$ in each marked
slot in order. Before the last insertion in slot $j$, its donor has
degree $k-U_j+1$, and each receiving factor of $Q$ already occurs in the
$s$ background slots and the preceding $j-1$ marks. Thus every
insertion is injective by \eqref{eq:releaseschedule}. The result is a
nonzero scalar multiple of the seed identity after multiplication by $Q$
in every slot. Canceling the operators gives the vanishing of the
starting expression. The lower-order surjection makes its $s$ copies of
$Q$ independent. Finally remove the background powers as in
Proposition~\ref{prop:transfer}: at the last moving slot for letter
$\ell$, the donor degree is $b-\sum_{v<\ell}p_v$ and the receiver degree
is $(s-1)p_\ell$. Condition~\eqref{eq:backgroundschedule} makes each
round injective. Pure powers span in every slot.
\end{proof}

For a fixed seed, place the marks in increasing order of $k-U_j$.
If any assignment meets \eqref{eq:releaseschedule}, this order meets it. Put the
background exponents in decreasing order to minimize the largest
right-hand side in \eqref{eq:backgroundschedule}. Moving $p\ge q$ ahead
of $q$ replaces the local maximum $\max(sq,q+sp)$ by
$\max(sp,p+sq)\le q+sp$. For a known lower-order threshold $B_s$ one
can now minimize over the finite orders of the positive entries in
\eqref{eq:markschedule}, and take the maximum with $k+B_s$ and the
background bound. In the double-marked row of Table~\ref{tab:chain}
the largest marking requirement is $4\cdot3+2+2=16$, both residual
marked degrees are five, and the two background requirements are
$4\cdot4=16$ and $4+4\cdot3=16$. The odd critical exceptions in
Proposition~\ref{prop:transfer} account for the extra degree saved in
the next two rows.

\section{Certifying the five image memberships}\label{sec:ranks}
By \eqref{eq:span}, the annihilator of $\im\mu_{a,k}$ consists of the
homogeneous equations of degree $a$ on $\Sym^k V$ that vanish on products
of $k$ linear forms. A weight of the dual is indexed below by its unsigned
exponents. If evaluation on products has full column rank on a weight
space, the corresponding primal weight space lies in the image.
More economically one can evaluate on highest vectors for a binary
subgroup: an invariant kernel is a sum of binary strings, each determined
by its highest line. Thus it suffices to test every string meeting the
weight of the specified vector, with its full multiplicity.

The matrices have integer models. In coordinates
$c_{d,j}=[x^{k-d}y^{d-j}t^j]P$ the binary raising operator on the last
two letters is $E c_{d,j}=(d-j+1)c_{d,j-1}$, with $Ec_{d,0}=0$.
Act by the product rule on a degree-$a$ monomial. The multiset of its
$a$ binary degrees is preserved, so the kernel basis may be computed one
multiset at a time. Evaluate on $\prod_i(x+u_i y+v_i t)$. If evaluation
has full rank on the modular kernel of $E$, the stacked matrix of $E$
and the evaluation rows has a full-size minor nonzero modulo the prime.
Lifting the sampled parameters to integers proves the characteristic-zero
assertion. The same argument applies to four letters and to the
evaluation equations below. For the first two letters one can couple
binary strings group by group, fixing the degree of the third letter in
each group. All string lengths involved are less than the prime, so
divided powers and the Clebsch--Gordan changes of basis use invertible
denominators. Random evaluation points select rows; the proof uses the
rank of the resulting matrix.

\begin{verification}\label{ver:seeds}
The four vectors in the first four rows of Table~\ref{tab:chain} are in
their indicated canonical images.
\end{verification}
For order six the weight is $(16,16,5,5)$. Exchanging $t,z$ fixes the
seed. On the balanced weight of
$\det^h\Sym^{10-2h}\C^2$ this exchange acts by $(-1)^h$.
The only required indices are $h=0,2,4$. For seven the entire weight
$(24,18,7)$ can be used. For eight and nine decompose in the first two
letters at third degree $7$ and $8$, respectively. The remaining weight
has total $57$ or $73$ and index $h$ means highest weight $(57-h,h)$
or $(73-h,h)$. Table~\ref{tab:ranks} gives the exact rank outputs.

\begin{table}[ht]
\centering\small
\caption{Image tests through order nine. Each recorded rank equals the
number of tested columns. Ranges are inclusive.}\label{tab:ranks}
\begin{tabularx}{\linewidth}{@{}r l r X@{}}
\toprule
$a$ & test & prime & ranks in increasing index\\
\midrule
6 & $t,z$, $h=0,2,4$ &251& 22\,320, 108\,256, 103\,843\\
7 & full $(24,18,7)$ &251& 29\,489\\
8 & full $(35,21,8)$ &251& 198\,678\\
8 & $x,y$, $23\le h\le28$ &251& 14\,426, 13\,100, 11\,216, 8\,880, 6\,146, 3\,146\\
9 & $y,t$, $(48,24,9)$, $0\le h\le9$ &251&
1\,368, 4\,796, 13\,444, 29\,232, 56\,107, 94\,859, 147\,662,
210\,856, 281\,786, 351\,279\\
9 & $x,y$, $25\le h\le29$ &251&112\,973, 118\,007, 120\,650, 120\,792, 117\,933\\
9 & $x,y$, $30\le h\le33$ &239&112\,166, 103\,222, 91\,406, 76\,788\\
\bottomrule
\end{tabularx}
\end{table}

To read the binary tests in Table~\ref{tab:ranks}, fix a total degree
$N$ and a third-letter degree $\delta$. The first two letters then have
degree $N-\delta$. Restricting a $\GL_3$ type $\lambda$ to
$\GL_2\times\GL_1$ gives the binary highest weight
$(N-\delta-h,h)$ at third-letter degree $\delta$ precisely when
\begin{equation}\label{eq:ternary-branching}
                     \lambda_1\ge N-\delta-h\ge\lambda_2\ge h\ge\lambda_3 .
\end{equation}
Indeed the boxes carrying the third letter form a horizontal strip of
size $\delta$. Removing that strip leaves the two-row diagram
$(N-\delta-h,h)$, which gives exactly these interlacing inequalities.
We also use the weight criterion: $\lambda$ contains a weight $\gamma$
of size $N$ if it dominates the decreasing rearrangement of $\gamma$.
A full-rank test at $\gamma$ therefore detects every such type.

For $a=8$ the seed weight is $(29,28,7)$ and $N=64$. At $\delta=7$
and $h\le22$, \eqref{eq:ternary-branching} gives $\lambda_1\ge57-h\ge35$
and $\lambda_3\le7$. Thus $\lambda_1+\lambda_2\ge57>35+21$, so this type
contains the tested weight $(35,21,8)$. The horizontal tests at
$23\le h\le28$ finish the check. For $a=9$ the seed weight is
$(40,33,8)$ and $N=81$. At $\delta=8$ and $h\le25$, the same rule gives
$\lambda_1\ge73-h\ge48$ and $\lambda_3\le8$, hence $\lambda_1+\lambda_2\ge73\ge48+24$.
These types contain $(48,24,9)$. The last two rows of the table cover
the remaining horizontal indices. This proves Verification~\ref{ver:seeds}.

\subsection{The balanced decic seed}
In three variables put $M=(x^5y^5)^{\odot9}\odot xt^9$. Polarization
gives an equivariant map from
$\Sym^{46}V\otimes\Sym^{45}V\otimes\Sym^9 V$ taking
$X^{46}\otimes Y^{45}\otimes Z^9$ to $(X^5Y^5)^{\odot9}\odot XZ^9$.
Independent triples $(X,Y,Z)$ form the orbit of the standard basis
and are dense among all triples. Since the map is polynomial and its
values on pure powers span its image, that image is the linear span
of the orbit of $M$. By Pieri's rule each type in this
image has at most three rows and third row at most nine. We prove full
rank at $(10,10)$ on every such type.

Write $\lambda=(l,m,k)\vdash100$. By \eqref{eq:ternary-branching}
with $N=100$, choosing $(\delta,h)=(k,m)$ tests $\lambda$ itself.
We first use a few larger weight spaces to cover many types at once.
At $(49,48,3)$ the four highest spaces for the last two letters have
full ranks $5\,424$, $23\,194$, $75\,382$ and $192\,374$ modulo 239.
Every $\lambda$ with $k\le3$ dominates this weight because $l+m\ge97$
and $l\ge\lceil(l+m)/2\rceil\ge49$.

Next we verify the entire weight spaces at $(63,31,6)$ and $(70,21,9)$.
For the first, set $\delta=6$. If $h\le22$, interlacing gives
$l\ge94-h\ge72$ and $k\le6$, so the full test at $(72,19,9)$ suffices.
We test $23\le h\le31$ directly. For the second, $\delta=9$ and
$h\le19$ give $l\ge91-h\ge72$ and $k\le9$; only $h=20,21$ remain.
Table~\ref{tab:decic-weights} gives these ranks and one further layer,
$h=22$ at $\delta=9$. The verified weights cover $l\ge63,\ k\le6$
and $l\ge70,\ k\le9$, respectively. At $l=69$ the three types with
$7\le k\le9$ all interlace $(69,22)$ and are covered by the extra layer.

\begin{table}[htbp]
\centering\small
\caption{Binary highest-space ranks for the first decic weight tests, modulo $239$.
The indices $h$ run in increasing order within each row.}\label{tab:decic-weights}
\begin{tabularx}{\linewidth}{@{}llrX@{}}
\toprule
Weight or slice & Binary letters & $h$ & Full ranks\\
\midrule
$(72,19,9)$ & $y,t$ & 0--9 & 1\,470, 4\,737, 12\,329, 24\,734, 44\,003,
68\,414, 97\,918, 127\,098, 153\,454, 169\,816\\
$\delta=6$ & $x,y$ & 23--31 & 59\,820, 69\,854, 80\,272, 91\,511,
102\,769, 114\,452, 125\,578, 136\,633, 146\,432\\
$\delta=9$ & $x,y$ & 20--22 & 207\,573, 252\,830, 303\,951\\
\bottomrule
\end{tabularx}
\end{table}

For $k=4,5$ and $l<63$, Table~\ref{tab:decic-bands} uses
$(\delta,h)=(k,m)$. For instance, when $k=4$, the lower bound
$m\ge34$ comes from $l\le62$ and the upper bound $m\le48$ from $l\ge m$.
In each of the last three rows of the table the binary highest weight
is $(h,h)$. Interlacing then forces $m=h$, so a single test covers
a whole second-row band.

\begin{table}[htbp]
\centering\small
\caption{Decic branch tests for short third rows and fixed second-row bands.
Each rank is taken modulo $239$, in increasing order of $h$.}\label{tab:decic-bands}
\begin{tabularx}{\linewidth}{@{}rrX@{}}
\toprule
$\delta$ & $h$ & Full ranks\\
\midrule
4 &34--48&36\,359, 37\,127, 37\,695, 37\,473, 36\,995, 35\,657, 34\,032,
31\,527, 28\,787, 25\,189, 21\,462, 16\,992, 12\,523, 7\,476, 2\,628\\
5 &33--47&78\,854, 81\,719, 83\,557, 84\,343, 83\,865, 82\,134, 79\,016,
74\,576, 68\,755, 61\,685, 53\,399, 44\,088, 33\,875, 22\,982, 11\,607\\
6 &47&11\,982\\
8 &46&43\,254\\
10&45&121\,361\\
\bottomrule
\end{tabularx}
\end{table}

These binary widths are differences of adjacent weight multiplicities,
computed in the monomial basis above. For $6\le k\le9$ we have
$2m+k\le100$, hence $m\le47$. The tests just given settle $m\ge45$,
as well as $l\ge69$. In the remaining region $m\le44$, we use centered
spaces for $63\le l\le68$, $7\le k\le9$; the case $k=6$ there is
already covered by $(63,31,6)$. For $l\le62$ the degree equation gives
$m\ge38-k$. This leaves precisely the projected tests with
$6\le k\le9$, $38-k\le m\le44$.

\subsection{Centering and recovering the degree condition}\label{sec:centering}
Write a ternary decic as $P=\sum_{d=0}^{10}x^{10-d}P_d(y,t)$. On
$P_0\ne0$ normalize $P_0=1$ and translate $x$ to remove $P_1$.
A highest equation $F$ of type $(100-S,S-h,h)$ is homogeneous of
degree ten and invariant under $x\mapsto x+u y+v t$. Thus its
restriction $f$ to $P_0=1$, $P_1=0$ determines $F$. Monomials of $f$
have at most ten factors, total binary degree $S$ and $t$-degree $h$;
$f$ is still binary highest. The dimension of this ambient space is
\begin{equation}
 N(S,h)=[u^{10}v^Sw^h]\frac{1-w}{1-u}
              \prod_{d=2}^{10}\prod_{j=0}^d(1-u v^d w^j)^{-1}.
 \label{eq:center}
\end{equation}
The factor $1/(1-u)$ fills unused slots. Subtracting the adjacent
weight counts binary highest vectors in this dominant range.

There are two sources of linear equations on $f$. First, evaluate at
split decics $\prod_i(x+u_i y+v_i t)$ with $\sum u_i=\sum v_i=0$.
Second, take arbitrary binary $H_i$ of degree $i$ with $H_1=y$ and put
\[
 B_s=x^{10}+s\sum_{i=1}^{10}x^{10-i}H_i,\qquad z=-s/10 .
\]
After replacing $x$ by $x+zy$, write the $d$th binary coefficient as
\[
 C_d(s)=\binom{10}{d}(zy)^d+
             s\sum_{i=1}^d\binom{10-i}{d-i}(zy)^{d-i}H_i .
\]
Then $C_1=0$ and $f(C_2(s),\ldots,C_{10}(s))=F(B_s)$, of degree at
most ten in $s$. Its eleventh finite difference at every starting value
is zero. Centering by itself enlarged the space of possible polynomials;
the differences impose the degree bound lost in passing to the slice.

\begin{table}[ht]
\centering
\caption{Ranks on the centered binary highest spaces modulo 239. Each
entry equals $N(100-\lambda_1,h)$ in \eqref{eq:center}.}\label{tab:center}
\begin{tabular}{rrrr}
\toprule
$\lambda_1$ & $h=7$ & $h=8$ & $h=9$\\\midrule
68 & 69\,774&91\,327&110\,447\\
67 & 88\,841&118\,076&146\,102\\
66 &111\,705&151\,231&190\,312\\
65 &139\,151&191\,030&245\,087\\
64 &171\,312&239\,031&311\,323\\
63 &208\,978&295\,296&391\,089\\
\bottomrule
\end{tabular}
\end{table}

Every equation in Table~\ref{tab:center} vanishes on the sum of a
centered split evaluation and an eleventh difference. Lifting the
parameters gives rows over $\Z[1/10]$. Thus the full modular ranks
exclude complex highest equations in all eighteen types.

\subsection{Projection onto the 58 remaining highest spaces}
For $6\le k\le9$ and $38-k\le m\le44$ set $l=100-m-k$ and
$d_\lambda=[s_\lambda]h_{10}[h_{10}]$. We now test $d_\lambda$
evaluation columns for each type. Write $(x_1,x_2,x_3)=(x,y,t)$
and $c_\alpha(P)=[x^\alpha]P$ for a raw coefficient of a ternary
decic. We use the unsigned weight indexing from the start of the section.
In this convention the raising operator $E_{ij}$ on coefficient
functions is induced by $x_j\partial_{x_i}$ on the argument $P$:
\[
 (E_{ij}c_\alpha)(P)=[x^\alpha]\,x_j\partial_{x_i}P
       =(\alpha_i+1)c_{\alpha+e_i-e_j}(P)\qquad(\alpha_j>0).
\]
It gives zero when $\alpha_j=0$ and acts on products by the Leibniz
rule. Thus $E_{ij}$ moves one unit of coefficient weight from $j$ to $i$,
and $F_{ij}=E_{ji}$ reverses the move. For example,
$\alpha=(10-d,d-r,r)$ gives $E_{23}c_{d,r}=(d-r+1)c_{d,r-1}$
when $r>0$, exactly the binary convention above. The ternary extremal projector is
$P=P_{12}P_{13}P_{23}$, where
\[
 P_{ij}=\sum_{r=0}^{\lambda_j}
 \frac{(-1)^r F_{ij}^{\,r}E_{ij}^{\,r}}
 {r!\prod_{s=1}^{r}(\lambda_i-\lambda_j+j-i+s)} .
\]
Its image is $\ker E_{12}\cap\ker E_{23}$, the $d_\lambda$-dimensional
highest space \cite[Sec.~1]{Tolstoy}. The multiplicities are computed
independently by multiplying the weight character by the Weyl
denominator. All denominators in the projector are units at $239$:
the factors are at most $102$. Each root factor is self-adjoint in
the invariant Fischer pairing. The extremal projector kills the
lowering images, the orthogonal complement of the highest space, so
the reversed product gives the same projection.

Apply a split evaluation row to the projected columns. The implementation
either applies the transposes of the three root factors to the row, or
uses $P_{23}P_{13}P_{12}$ and supplies $\ker E_{12}$ directly as the
input of $P_{23}P_{13}$. The latter basis is obtained by coupling the
binary strings at fixed third-letter degrees. The string lengths are
at most $100$, so these changes of basis also have invertible
denominators at $239$. In either case a fixed linear combination of
the columns gives a matrix of width $d_\lambda$: permute the coordinates,
scale them by nonzero residues and add coordinates in the same bucket.
Rank $d_\lambda$ of this matrix exhibits $d_\lambda$ independent
evaluations on the rational highest space, by lifting the compression
coefficients and the sampled points. It therefore certifies the entire
isotypic component in the canonical image.

\begin{table}[ht]
\centering
\caption{Full projected ranks modulo $239$ at $(10,10)$.
For fixed $k$ the second row runs from $38-k$ through $44$.}
\label{tab:projected}
\begin{tabular}{rrrr}
\toprule
$k$ & Number of types & Sum of ranks & Largest rank\\
\midrule
6 &13&469\,400&42\,117\\
7 &14&800\,963&68\,087\\
8 &15&1\,290\,105&104\,941\\
9 &16&1\,954\,207&152\,940\\
\midrule
Total&58&4\,514\,675&152\,940\\
\bottomrule
\end{tabular}
\end{table}

\begin{verification}\label{ver:ten}
The balanced seed $M=(x^5y^5)^{\odot9}\odot xt^9$ belongs to
$\im\mu_{10,10}$.
\end{verification}
Table~\ref{tab:projected} records full rank in each of the $58$ types.
The individual dimensions and readout choices are in
\path{anc/a10/projected-types.tsv}. Each corresponding
\texttt{decic-proj-}$l$\texttt{-}$m$\texttt{-}$k$\texttt{.json}
in the same directory specifies the sampled minor by its parameters
and original pivot row indices. Sixteen types use three root factors
and 42 use the binary basis. Together with the preceding branch and
centering calculations these exhaust the types with $k\le9$. In
particular the orbit span of $M$ is in the image, as required for
the last step of Proposition~\ref{prop:chain}.

\subsection{Reconstructing the evaluation matrices and their minors}\label{sec:minors}
For a rank calculation the data are the ordered columns, the parameters
generating the rows, and the prime. The following details specify the
largest calculation. The other tests use the same elimination procedure.

\paragraph{Columns.}
In the centered calculation enumerate the nonincreasing lists
$(d_1,\ldots,d_{10})$ with $0\le d_i\le10$, $d_i\ne1$ and
$\sum d_i=S$, in increasing lexicographic order. For each list the
weight-$h$ monomials are indexed by $0\le j_i\le d_i$, $\sum j_i=h$,
with $j_i$ nondecreasing inside equal-degree groups. Enumerate these
tuples lexicographically. In the raising matrix the column of a
monomial contains, for each distinct factor $c_{d,j}$ with $j>0$,
the entry $(d-j+1)$ times the multiplicity of that factor, in the row
obtained by lowering one $j$. Row reduce over $\mathbb F_p$, taking
pivots from left to right. Set one free coordinate to one and all other
free coordinates to zero, in increasing free-column order, and solve
for the pivot coordinates. These are the evaluation columns. The code
checks full row rank of the raising matrix in each group and compares
the total number of columns with \eqref{eq:center}. In the largest
layer $(S,h)=(37,9)$ the two weight dimensions are $1\,209\,889$ and
$818\,800$. The difference is $391\,089$, spread over $1\,184$
nonempty kernel bases. For the uncoupled ternary and quaternary tests
the grouping retains the degrees of the spectator letters. The
horizontal tests combine groups by Clebsch--Gordan. For highest vectors
$v,w$ of binary string lengths $n,m$, the vector at coupling index $j$ is
\[
 \sum_{i=0}^j c_i F^{(i)}v\otimes F^{(j-i)}w,\qquad
 c_0=1,\quad c_{i+1}=-c_i\,\frac{m-j+i+1}{n-i}.
\]
Here $F^{(i)}=F^i/i!$ for the lowering operator. Applying the raising
operator cancels adjacent terms. Iterating this construction over the
groups gives all binary highest vectors with their multiplicities. The binary degrees are below $p$, so the displayed divisions are valid.

\paragraph{Rows.}
The centered and preliminary binary rank tests use NumPy PCG64 with
initial seed $20261201$. For each projected decic type the sampling
and column-compression seeds are stored in its own JSON certificate.
The reproduction commands specify the prime, slab sizes and any initial
slabs. These sizes matter because the arrays are filled in blocks.
For a slab intended to supply $s$ pivots generate
$m=32\lceil s/32\rceil+32$ candidate rows. In the centered case draw
uniform integers in $[0,p)$ as 32-bit signed arrays in C order:
first $(10,2,m)$ for the linear factors, next $(m,66)$ for the $H_i$,
then $(m)$ for the starting values on the affine lines. The last
factor's two coordinates are replaced by the negatives of the preceding
nine sums. The constant and linear pencil coefficients are fixed as in
Section~\ref{sec:centering}. For the ordinary ternary tests each of the $k$ factors uses an array
of shape $(2,m)$, and the four-letter tests use $(3,m)$. The row on a
centered monomial is its evaluation on the
centered split form plus the signed sum of its twelve translated
pencil evaluations. This defines every matrix entry before elimination.
For $p=239$ and a slab size of $16\,384$, the largest test generates
$391\,872$ candidates in 24 slabs.

\paragraph{Arithmetic and pivot selection.}
The production GPU kernels evaluate monomials by integer multiplication
and reduction after each factor. Basis projection and row updates use
signed 8-bit representatives in $[-\lfloor p/2\rfloor,\lfloor p/2\rfloor]$,
integer matrix multiplication with signed 32-bit accumulation, and
reduction modulo $p$. If the contracted length is $L$, every partial
sum has absolute value at most $L\lfloor p/2\rfloor^2$. In elimination
the prescribed slabs have $L\le24\,576$, and
$24\,576\cdot125^2+125<2^{31}$. Basis changes have their own width
checks. The largest centered layer has at most $4\,713$ raw monomials
per nonempty group, padded to a multiple of 32. Each centered row
adds one split evaluation to the twelve terms of the eleventh finite
difference. All thirteen terms and their integer weights are reduced modulo $p$.
The GPU ranks therefore use integer arithmetic throughout.

Before new pivots are chosen, subtract multiples of the saved normalized
rows to clear all previous pivot columns. In the next $w\le256$ columns
select $w$ independent rows among at most $w+32$ candidates by modular
elimination on the CPU. Invert their square pivot block, normalize the
rows, and update the remaining columns. Failure to find all $w$ pivots
stops the test. To see what has been certified, let $A$ be the original
matrix restricted to the already selected rows and columns. For the
next selected rows and columns write the enlarged minor as
\[
 \begin{pmatrix}A&B\\ C&D\end{pmatrix}.
\]
The new pivot block is $D-CA^{-1}B$. Its invertibility shows that the
enlarged \emph{original} minor has nonzero determinant. Induction
therefore identifies a square minor on all evaluation columns.
Full rank on a modular basis of $\ker E$ means the original integer
raising and evaluation matrices have trivial common kernel modulo $p$.
Some full-size minor of their stack is consequently nonzero in
characteristic zero. This last argument uses integer matrices before the
choice of a modular kernel basis.

\paragraph{Independent determinant check.}
The verification data specify the selected original row indices in pivot order,
together with $p$, the seed, the slab size and $(S,h)$, for the
$391\,089$-column layer. They specify a particular square submatrix of
the preceding evaluation matrix. The CPU program
\path{anc/a10/check-centered-minor.py} reconstructs it using a separate
implementation of the raising matrix, centering and finite differences.
It computes the kernel bases by FLINT row reduction, regenerates the
selected evaluations and multiplies the determinants of successive
Schur complements over $\mathbb F_p$. It can check a leading sequence
of complete 256-column panels or the entire minor. Only normalized
upper blocks need be kept on disk. In the supplied pivot order, the
independent replay gives determinant $125\bmod239$ for the leading
$2\,048$-square submatrix. As a further check on the normalized GPU
block, let $A$ be that submatrix and $B$ the same rows in the next
sixteen columns. The stored right-block entries $U$ satisfied $AU=B$
entrywise on the independently reconstructed evaluations. The full
$391\,089$-column rank was obtained by the GPU computation over all
$1\,528$ pivot panels. The independent CPU replay of this layer
covers the leading eight panels and the sixteen-column check above.

The CPU verifier's block products use binary64
matrix multiplication on nonnegative residue representatives, with the
explicit test $L(p-1)^2<2^{53}$. Every product and partial sum is then
an exactly representable integer, and the result is converted back to
integer before modular reduction. The pivot inverses and determinants
are computed in the finite field.

For an independent check in the other characteristic, consider the
$a=9$, $h=1$ entry of Table~\ref{tab:ranks} for the weight $(48,24,9)$.
Fix a degree multiset $d_1+\cdots+d_9=33$ and put
$M_0=\prod_i c_{d_i,0}$. For each distinct positive $d$ in the list let
$M_d$ replace one $c_{d,0}$ in $M_0$ by $c_{d,1}$. Since $EM_d=dM_0$,
a kernel basis is $d_0M_d-dM_{d_0}$ for $d\ne d_0$, where $d_0$ is the
least positive degree. This gives $4\,796$ columns. Multiplying the nine
linear factors modulo $t^2$ supplies every needed coefficient directly.
The determinant on the first $4\,796$ sampled rows in the order of
\path{anc/a9/check-first-primitive.py} is $42\bmod251$, by integer modular
arithmetic on the CPU.

As a small complete example in the same decic map, $(S,h)=(20,4)$
gives a $1\,013$-column layer. With $p=239$ and slabs of size 256 the
independent evaluator reproduces all $1\,026\,169$ entries of the selected
square matrix and gives determinant $236$ for the supplied row set.
Appendix~\ref{sec:reproduce} gives the replay commands.

\section{The finite multiplicity comparisons}\label{sec:finite}
C++ file paths in this section are relative to \path{verification/}
in the separate verification repository. The Python commands for the
accompanying source package use paths beginning with \path{anc/}.

Fix $a$. Write $F_b(\lambda)=[s_\lambda]h_a[h_b]$ and
$Q_b(\lambda)=[s_\lambda]h_b[h_a]$. Here $s_\lambda$ and $h_d$ are the
Schur and complete homogeneous symmetric functions. Only $\ell(\lambda)
\le a$ can contribute to $F_b$. There are
$p_a(ab)=[z^{ab}]\prod_{i=1}^a(1-z^i)^{-1}$ such partitions. Already
in degrees 33 through 39 for $a=9$ this is more than $10^{11}$ shapes.
We first give the inequalities that allow an entire family of shapes
to be compared at once.

\subsection{Upper bounds in row-gap coordinates}
Let $\bar\lambda=(\lambda_2,\ldots,\lambda_a)$ and let $U$ be the
standard $(a-1)$-dimensional representation of $S_a$. Set
$I_a(\nu)=\dim(\Sch_\nu U)^{S_a}$. The following bounds explain the
source side of the comparisons:
\begin{align}
 F_b(\lambda)&=\dim\big((\Sch_\lambda\C^a)_{(b^a)}\big)^{S_a},
 &F_b(\lambda)&\le I_a(\bar\lambda), \label{eq:label}\\
 F_b(\lambda)&=I_a(\bar\lambda) \quad (b\ge\lambda_2),
 &F_b(\lambda)&=F_{M-b}(\lambda^\vee)\quad(M\ge\lambda_1,\ M\text{ even}).
 \label{eq:complement}
\end{align}
Here $\lambda^\vee=(M-\lambda_a,\ldots,M-\lambda_1)$. The label-space
identity follows by taking the $(b^a)$ part in the Cauchy decomposition
on $V\otimes\C^a$ and then taking $S_a$-invariants. Dualizing the label
factor introduces $\det^M$, trivial on permutations for even $M$.

For the upper bound, represent a highest vector by a polynomial in $a$
rows, homogeneous of degree $b$ in each row. Set the first variable of
each row equal to one. The other entries determine the missing exponents,
so this chart restriction is injective. The highest equations for the
first column make the resulting polynomial invariant under simultaneous
translation of all rows. It depends only on their differences, on which
$S_a$ acts by $U$. The other highest equations give weight $\bar\lambda$
and the Cauchy formula gives the bound. If $b\ge\lambda_2$ there is
room to homogenize every row of every such polynomial: a product of
column minors of shape $\bar\lambda$ has $\lambda_2$ minors, each of
degree at most one in an individual row. This remains true after
centering rows by multilinearity and alternation. Homogenization
recovers the highest equations. This fixed-$a$ stability also follows
from Sarkar's first-row formula \cite[Sec.~6]{Sarkar}; simultaneous
stability in the two parameters was studied by Bowman and Paget
\cite{BP}. In particular if $\lambda_2<b$, subtracting $a$ from the
first row preserves the source and multiplying by the target highest
weight $(a)$ gives the needed induction from $b-1$.

Put $g_i=\lambda_i-\lambda_{i+1}$ with $\lambda_{a+1}=0$.
Addition of partitions is addition of gap vectors, and $\sum i g_i=ab$.
On a box $l_i\le g_i\le h_i$ the Weyl dimension of
$\Sch_{\bar\lambda} U$ is bounded by its value at the upper endpoint:
every numerator factor is a positive constant plus a sum of gaps.
For a sharper upper bound average the absolute characters over $S_a$.
For $n=a-1$ put $L_i=\nu_i+n-i$ and
\[
 A_j(\nu)=\max_{|J|=j}
   \frac{\prod_{i<i',\ i,i'\in J}(L_i-L_{i'})}{\prod_{d=1}^{j-1}d!}.
\]
If a permutation on $U$ has distinct eigenvalues $z$ of multiplicities
$m_z$, its trace on $\Sch_\nu U$ has absolute value at most
\begin{equation}
          \frac{n!}{\prod_z m_z!}\prod_z A_{m_z}(\nu).
 \label{eq:confluent}
\end{equation}
Indeed in the confluent Weyl formula group the columns at each
eigenvalue and expand in blocks. Derivatives of orders
$0,\ldots,m_z-1$ give the Vandermonde quotient in $A_{m_z}$.
The remaining denominator $\prod_{z<z'}|z-z'|^{m_zm_{z'}}$ is at least
one: its square is a nonzero rational algebraic integer, by Galois
invariance of the eigenvalue multiset. Each $A_j$ again increases in
the gaps. We apply this both to $\bar\lambda$ and to the tail of the
even-width complement. The resulting upper bounds hold simultaneously
throughout the box. Logarithmic bounds used in the programs are rounded
outwards using integer powers and bit lengths.

\subsection{Lower bounds from products}
Let $H_d(\mu)$ be the highest-weight space of weight $\mu$ in the
degree-$d$ part of $\Sym(\Sym^a V)$, of dimension $Q_d(\mu)$. Products
of highest vectors are highest. Write $M=Q_d(\mu)$ and $N=Q_e(\nu)$.
For two nonzero spaces, choose bases of distinct leading monomials.
The products along an increasing chain give $M+N-1$ independent
vectors. We also use the bound
\begin{equation}
 Q_b(\lambda)\ \ge\
 \left\lceil\binom{b}{d}^{-1}
       \sum_{\mu+\nu=\lambda} Q_d(\mu)Q_{b-d}(\nu)\right\rceil .
 \label{eq:collision}
\end{equation}
For a fixed product monomial of degree $b$, choose which $d$ of its
$b$ variable occurrences came from the first factor. This determines
both monomials, hence also their weights. Thus across all weight
splittings there are at most $\binom bd$ pairs per leading monomial.
For several ordered factors the same argument gives a multinomial
denominator.

Two ways of using these inequalities over a box will be important.
For even inner degree $a$, the theorem of B\"urgisser, Christandl and
Ikenmeyer \cite{BCI} gives $Q_t(\delta)>0$ for every even partition
$\delta$ of $at$ with $\ell(\delta)\le t$. In a fixed gap-parity class
choose a weight $\eta$ of degree $d$ whose gaps are at most the lower
endpoint and of the same parity. If at every point the residual height
is at most $b-d$, multiplication gives the single lower bound
$Q_b(\lambda)\ge Q_d(\eta)$ throughout. The height condition can be
tested at the endpoints by requiring zero residual gap above the
permitted height. A second, fixed low-degree factor can be included
before this test.

In the nonic calculation one can also fix $k-1$ factors of the same
weight $\mu$ and degree $d$, with $k=2$ or $3$, and let the last
factor \emph{vary with the point}. Subtract $(k-1)g(\mu)$ from the gap
box and put $e=b-(k-1)d$. A range minimum $N>0$ in the degree-$e$
target table over the translated box and a value $M=Q_d(\mu)>0$ give
\begin{equation}
 Q_b(\lambda)\ \ge\ \max\left\{M,N,\frac{M^{k-1}N(d!)^{k-1}e!}{b!}\right\}.
 \label{eq:variable}
\end{equation}
The first two bounds fix all but one factor, the last uses the ordered
splitting count. Thus the box can be accepted even when no single
residual weight works at every point.

\subsection{Occurrence in the symmetric algebra of nonics}
\begin{proposition}\label{prop:occ}
If $b\ge10$, $\lambda\vdash9b$, $\ell(\lambda)\le9$ and every row
below the first has even length, then $Q_b(\lambda)>0$. The threshold
is sharp among claims valid for every such shape.
\end{proposition}
For odd inner degree $2n+1$, Ikenmeyer's theorem gives the family
$2\eta+(b)$, $|\eta|=bn$, $\ell(\eta)\le b$
\cite[Theorem 6.2.2]{Thesis}. In the earlier family the gap between the first two rows is at least $b$.
Proposition~\ref{prop:occ} reaches gap zero in even degree and gap one
in odd degree.
\begin{proof}
For $b=2t$, write $\lambda=2\eta$ with $|\eta|=9t$. Partition the
columns of $\eta$ into minimal nonempty packets with sum of heights
zero modulo nine. Each packet has at most nine columns by the
partial-sum argument in $\Z/9$. A column of height nine is a singleton
packet; all other packets have heights at most eight. Their areas are
therefore $9c$ with $1\le c\le8$. For $t\ge13$ choose packets totaling
$9u$ with $5\le u\le8$: choose one with $c\ge5$ if available,
otherwise accumulate until the first sum of at least five.
Both $u$ and $t-u$ are at least five. The two column sets add rowwise
to $\eta$, so multiplication reduces to smaller even degrees.

For $b=2t+1$, write $\lambda=2\eta+(1)$, $|\eta|=9t+4$. Extract
minimal zero-sum packets until no such packet remains. At most eight
columns of height at most eight remain. For $t\ge13$ the available
packets contain at least $9t+4-64\ge57$ cells, enough to choose $u$
as above. The residual factor has shape $2\beta+(1)$ of smaller odd
degree, so the same induction works.

It remains to check $5\le t\le12$ in each parity. The finite calculation
enumerates the columns of the half-partition, using a positive target
table entry, a square, a rectangular shift or two occurring factors.
Otherwise it computes the requested coefficient by the recurrence below.
All $27\,228\,207$ base shapes pass (\path{a9/occurrence.cpp}).
For sharpness take $\lambda=(11,10^7)$ at $b=9$. At the diagonal we may compute the source. Its even-width complement
in width 12 is $(12,2^7,1)$ at degree three by \eqref{eq:complement}.
The signed-strip recurrence below gives
$[s_{(12,2^7,1)}]h_9[h_3]=0$.
\end{proof}

\subsection{Arithmetic at the leaves}
Set $C_j(\lambda)=[s_\lambda]h_j[h_d]$ in $r$ variables, $C_0(0)=1$.
The logarithmic derivative of the symmetric algebra character gives
\[
 jC_j(\lambda)=\sum_{i=1}^j\sum_{\mu}
           [s_\lambda]\,h_d(X^i)s_\mu(X)\ C_{j-i}(\mu).
\]
With $\delta=(r-1,\ldots,0)$, $L=\lambda+\delta$ and $U=\mu+\delta$,
the strip coefficient for $|\lambda|-|\mu|=id$ is
\[
        \det\big({\bf1}_{U_k\le L_h,\ U_k\equiv L_h\pmod i}\big)_{h,k}.
\]
This follows by multiplying by the Weyl denominator. Grouping by residues
makes the supports nested within each block; the determinant is $0$ or
$\pm1$. Subtracting multiples of $i$ from $L$ and sorting gives every
nonzero predecessor with its sign \cite[Sec.~3]{Six}. In particular
$\mu_j\le\lambda_j$ for every $j$, so upper bounds on the sizes of tails
give closed regions for the recurrence. For isolated queries one can
enumerate all their predecessors down to a stored layer, then evaluate
in increasing degree. The divisions are exact over $\Z$ or by units
modulo $P=2^{107}-1$. Since $Q_b\ge0$, the least nonnegative target
residue is a lower bound. On the source side a residue is used as the
value only with a proven upper bound below $P$.

For example, \path{anc/a9/uniform.py} bounds \eqref{eq:confluent} for
\emph{all} nonic shapes through $b=62$. Each Vandermonde factor
$i'-i+\sum_{j=i}^{i'-1}g_j$ for $2\le i<i'\le9$ is divided
by its value at the reference point
\[
                  (g_2,\ldots,g_8)=(26,33,28,22,15,9,3).
\]
The coordinates here are the seven successive gaps
$g_j=\lambda_j-\lambda_{j+1}$ of $\bar\lambda$. Adding a constant to
all eight parts leaves every Vandermonde difference unchanged.
The arithmetic--geometric mean inequality bounds the product
of the ratios by a power of their arithmetic mean. The sum of the ratios
has the form $A+\sum_{j=2}^8 c_jg_j$ with $c_j\ge0$. Since
$\sum_{j=2}^8 jg_j\le9b$, its variable part is at most
$9b\max_{2\le j\le8}(c_j/j)$. The rational calculation,
averaged over the 30 cycle types, gives
\[ F_b(\lambda)\le 12\,752\,193\,639\,223\,388\,020\,619\,487\,097\,772<2^{104}. \]
For the octic narrow band the Weyl dimension in \eqref{eq:label} is
checked below $P$ individually. For larger octic shapes the fallback
computes the exact source by the signed-strip recurrence with memoization
in \path{a8/source.hpp}.

\begin{verification}\label{ver:windows}
$F_b(\lambda)\le Q_b(\lambda)$ for every shape in the ranges of
Table~\ref{tab:windows}.
\end{verification}
\begin{table}[ht]
\centering\small
\caption{Finite comparisons. A full table includes every shape with at most
$a$ rows. Intersections with the canonical ranges are included in the
verification programs.}\label{tab:windows}
\begin{tabularx}{\linewidth}{@{}r l X@{}}
\toprule
$a$ & $b$ & computation\\
\midrule
7 & $7$--$20$ & full tables, integral signed strips\\
7 & $21$--$35$ & five-row table, rectangular shift, long first row, highest-weight bounds and closed band\\
8 & $8$--$18$ & full tables, integral signed strips\\
8 & $19$--$48$ & parity boxes, rectangular and first-row shifts, closed band and exact fallback\\
9 & $9$--$12$ & identity on the diagonal, full tables for $10$--$12$\\
9 & $13$--$17$ & full source, full target through 16, products and local target recurrence at 17\\
9 & $18$--$21$ & second-row intervals, simple-root transfers and selected predecessors\\
9 & $22$--$39$ & occurrence, variable factors, fixed-tail comparisons and residual recurrence\\
10& $10$--$18$ & identity and full tables, integral or modular signed strips\\
11& $11$--$15$ & identity and full tables by residue groups\\
12& $12$--$13$ & identity and full table by residue groups\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Seven and eight rows}
\paragraph{Seven.}
For $21\le b\le35$, shift from $b-8$ if $\lambda_7\ge8$.
The source is unchanged by the even determinant twist in
\eqref{eq:label}. For the target a product of the eight maximal minors
of a $7$-by-$8$ matrix is symmetric in its columns (six sign changes
for a transposition), multihomogeneous of degree seven, and nonzero.
It supplies the weight $(8^7)$ at degree eight. Put
$t=7b-\lambda_1=\sum_{i=2}^7\lambda_i$, the number of cells below
the first row. If $t\le b$, the first-row chart lemma of
\cite[Sec.~2]{Six} applies with seven slots. In that chart a row-symmetric monomial orbit of degree $t$
is a polynomial in polarized elementary multisymmetric functions with
at most $t$ factors, by Newton and inclusion--exclusion on repeated rows.
There is room for all factors in degree $b$. At most five rows are tested
directly. For the remaining shapes with $\sum_{i>3}\lambda_i>10$, the
source bound in \eqref{eq:label} or its complement is compared with
products from degrees at most 20. All $366\,062\,159$ such candidates
pass. A separate closed recurrence tests the entire band
$\sum_{i>3}\lambda_i\le10$ ($3\,849\,610$ shapes).

\paragraph{Eight.}
Now shift by $(8^8)$ using the even-partition theorem, or shorten the
first row by \eqref{eq:complement}. The band is
$\sum_{i>3}\lambda_i\le12$. For the remaining domain use boxes of
fixed gap parities; $g_1$ follows from the degree. Split an unsuccessful
box along a coordinate in steps of two; at a singleton enumerate every
compatible degree and try individual factor splittings, then evaluate
the source exactly if needed. The table and band calculations cover all
complementary regions. Of $41\,261\,520\,394$ candidates outside the
band and the reductions, $2\,395$ reach the final exact source fallback;
the separate band comparison covers $32\,375\,160$ shapes.

For a concrete box start with $\eta=(40,32,24,16,12,10,6,4)$ in degree
18. Use its gaps as lower endpoints and $(14,12,12,18,8,16,10,4)$ as
upper endpoints. Retain its parities and degrees $b=\sum i g_i/8\ge26$
integral. There are $9\,472$ points. Every even residual has at most
eight rows and residual degree at least eight. At the upper corner the
Weyl dimension for the tail $(80,68,56,38,30,14,4)$ is
$797\,209\,763\,343\,926\,069\,513\,376$; throughout the box the target
is at least $Q_{18}(\eta)=62\,777\,917\,369\,864\,326\,370\,865\,344$.
Thus a single entry proves all $9\,472$ comparisons.

\subsection{Exhausting the nonic domain}\label{sec:coverage}
The input at degree $b$ is the set of \emph{all} nine-part weakly
decreasing nonnegative tuples of sum $9b$, including tuples with zero
source multiplicity. The result attached to a point is the inequality
$F_b(\lambda)\le Q_b(\lambda)$. There are three ways to discharge it:
transfer an inequality from a smaller degree, use an independently
verified subdomain, or exhibit bounds $F_b\le U\le L\le Q_b$.
Each recursive call carries this obligation for every feasible shape
in its input region.

For $13\le b\le16$ compare $89\,747\,383$ entries in full tables
in the four degrees combined. At 17 the source table has $60\,188\,427$
entries; $17\,184$ are zero, $56\,711\,333$ are covered by a small
occurring factor and the rest by the local target recurrence.

\paragraph{Induction and direct subdomains.}
The identity at degree nine and the small tables start the induction.
In degrees $b\ge18$ the first-row shift is available when
$\lambda_2<b$. The size equation gives $\lambda_1\ge b+8$, so removing
nine cells from the first row gives a partition. Equation~\eqref{eq:complement}
preserves $F$, and multiplication by the occurring $(9)$ preserves the
lower bound on $Q$. For $b\ge19$ and $\lambda_9\ge10$, remove $(10^9)$:
the even label twist preserves $F$ and the occurring rectangle preserves
the target bound. The predecessor degrees $b-1,b-10$ are strictly
smaller and at least nine. The shifts may overlap.

Table~\ref{tab:routes} gives the subdomains handed to other verifiers.
Each entry certifies the multiplicity inequality throughout that subdomain.
Tables used only to bound one side enter at the point of comparison.
\begin{table}[htbp]
\centering\small
\caption{Additional nonic domains used by the interval and box comparisons.}\label{tab:routes}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
$b$ & Predicate & Companion program\\ \midrule
18--21 & $\ell(\lambda)\le5$ or $\lambda_1\le28$
    & \path{short.cpp}, \path{fiber-comparison.cpp}\\
22--39 & $\ell(\lambda)\le5$ through 34, $\ell(\lambda)\le4$ thereafter
    & \path{short.cpp}\\
22--39 & $\sum_{i=3}^9\lambda_i\le12$ & \path{rim.cpp}\\
22--39 & $\lambda_1\le b+9$ & \path{complement.cpp}\\
22--39 & $(\lambda_3,\ldots,\lambda_9)\le (12,7,6,5,4,3,2)$
    & \path{binary-fibers.cpp}\\
31--39 & same tail $\le (44,8,5,4,3,2,2)$
    & \path{binary-fibers.cpp}\\
33--39 & same tail $\le(90,9,5,4,3,2,2)$ or $\le(19,12,9,7,5,5,4)$
    & \path{binary-fibers.cpp}\\
\bottomrule
\end{tabularx}
\end{table}
The filenames in Table~\ref{tab:routes} are relative to \path{verification/a9/}, and tail bounds
are coordinatewise. The two short-row runs enumerate all eligible
partitions in four or five variables and use the stable first-row shift
or a direct comparison. The narrow band is closed under signed strips.
For the width predicate in degrees 22--39 take $d\in\{9,10\}$ of the
same parity as $b$. Complementing in width $b+d$ sends \emph{every}
eligible source to a partition of $9d$ and preserves its multiplicity.
The verifier enumerates that small table and inverts the complement,
checking the target at the original shape. The fixed-tail verifier uses
the two character extractions of Appendix~\ref{sec:charts} on all legal
second rows. These are separate checks even when their domains overlap.

\paragraph{Second-row intervals, $18\le b\le21$.}

After the shifts and direct comparisons above, fix the tail $\tau$ below the first two rows and write $A=9b-|\tau|$.
The second row $u$ of each remaining shape varies in the integer interval
$[\max(b,\tau_1),\min(\lfloor A/2\rfloor,A-29)]$. Multiplication by an
occurring weight $\gamma$ translates an interval of table entries by
$\gamma_2$. Unions of these translated sets give simultaneous comparisons.

An explicit loop is as follows. Write $\lambda_3=v$ and take $0\le v\le3b$.
Generate weakly decreasing $\lambda_4,\ldots,\lambda_9$ from $v$
downwards. A partial tail of mass $m$ leaves at least
$\max(b,v)+\max(29,v)$ cells for the first two rows, so a proposed
next part exceeding the remaining budget can be dropped. At a complete
tail, discard $\lambda_6=0$ and, for $b\ge19$, $\lambda_9\ge10$ by the
preceding subdomains or shift. Initialize one live bit for \emph{every}
$u$ in the displayed interval. Clear a bit only for an occurring factor
whose translated target entry reaches the bound for that bit. Pass every
still-set bit to the individual comparison below. The map
$(\tau,u)\mapsto(9b-|\tau|-u,u,\tau)$ is a bijection onto the remaining
domain. Its inverse reads off the tail and the second row.

There is a check independent of this tail recursion. Fix the first two
rows $x\ge29$, $b\le y\le x$, and set $t=9b-x-y\ge0$. Write
$p(r,y,t)$ for the number of partitions of $t$ with at most $r$ rows
and width at most $y$. The required number of tails at $(x,y)$ is
\[
 p(7,y,t)-p(3,y,t)
      -\mathbf{1}_{b\ge19}\,p(7,y-10,t-70).
\]
The first subtraction removes shapes with $\lambda_6=0$. The second
removes those with $\lambda_9\ge10$, by deleting ten cells from each of
the seven tail rows. These two excluded families are disjoint.
We set $p(r,y,t)=0$ if any argument is negative. For $r=0$ or $y=0$
and nonnegative arguments the count is $\mathbf{1}_{t=0}$. Otherwise
\[
              p(r,y,t)=p(r-1,y,t)+p(r,y-1,t-r).
\]
The first term counts partitions with an empty last row. For the others,
deleting the first column removes $r$ cells and reduces the allowed
width by one, giving the second term. Summing over $x,y$ gives
$87\,822\,903$, $128\,796\,182$, $185\,643\,152$ and $262\,844\,024$,
respectively. The coverage check compares these numbers with the lengths
of the intervals emitted by the actual iterator.

An additional transfer at a simple root $\alpha_i$ works even when the
desired difference of partition weights does not occur. Let $D$ be the
corresponding lowering operator, $g\in H_e(\nu)$ an irreducible
polynomial and $f\in H_d(\mu)$. Write $m=\mu_i-\mu_{i+1}>0$ and
$n=\nu_i-\nu_{i+1}>0$. Then
$W_g(f)=n(Df)g-mf(Dg)$ is highest of weight $\mu+\nu-\alpha_i$ by
the raising-operator commutator. If $f=g^s h$, $g\nmid h$, division
by $g^s$ and reduction modulo $g$ gives $(ns-m)hDg$. Since $Dg$ has
the same degree as $g$ and a different weight, $g\nmid Dg$.
Consequently the kernel is zero unless $m=sn$, when it is exactly
$g^s H_{d-se}(\mu-s\nu)$: the latter quotient has zero string length
at this root. Indecomposability of $(e,\nu)$ among occurring weights
implies irreducibility of its highest polynomials, since the connected
Borel group preserves each prime factor line. The four interval
calculations finish with $560\,995$, $70\,020$, $1\,030$, and $919$
direct target queries, respectively.

For example, at $b=18$ take
$\lambda=(32,31,16,15,15,15,15,13,10)$. Removing $(10^9)$ would give
degree eight, below the induction range. Put $\mu=(23,22,16,15,15,15,15,13,10)$
and $\nu=(10,8)$. The quadratic weight $\nu$ occurs and is indecomposable,
as the sole linear weight is $(9)$. For the first simple root the gaps
are $m=1,n=2$, so $W_g$ injects $H_{16}(\mu)$ into $H_{18}(\lambda)$.
The small target table gives $Q_{16}(\mu)\ge626\,332\,650\,493\,104\,560$,
whereas the source is $237$. The root step covers this point even though
the difference $(9,9)$ has multiplicity zero in $h_2[h_9]$.

\paragraph{Gap boxes, $22\le b\le39$.}
Use Proposition~\ref{prop:occ} to translate in gap parity classes and
\eqref{eq:variable} for the variable last factor. Besides the
full-height and first-row shifts, the algorithm uses tables of short
partitions and charts indexed by the tail $\tau$ below row two. To see
how to compute a complete chart, let $\Phi_b$ be either $h_9[h_b]$
or $h_b[h_9]$ and define
\[
 C_\tau(\Phi_b)=(1-z)[s_\tau(Y)]\!
 \left(\Phi_b(1,z,Y)\prod_{y\in Y}(1-y)(1-y/z)\right).
\]
The product accounts for the Weyl factors between the first two letters
and the tail. The factor $1-z$ supplies the Weyl factor of the first
two letters themselves. Thus $[z^u]C_\tau(\Phi_b)$ is the multiplicity
for $(9b-|\tau|-u,u,\tau)$ whenever these parts form a partition.
A single Laurent polynomial gives all legal second rows $u$ for this
tail. Appendix~\ref{sec:charts} derives a recurrence for these polynomials
and handles tails wider than the inner degree.

In degrees 33--39 the exterior of the last two charts, after the
rectangular shift, is a disjoint union of the roots described below.
Before any other reductions the $8\,455$
root boxes contain $96\,209\,277\,482$ shapes. The chart union accounts
for $101\,559\,388$, and the shapes reduced by removing $(10^9)$ for
$10\,129\,956\,783$. Together the three counts give
$\sum_{b=33}^{39}p_9(9b)=106\,440\,793\,653$, the total in the
\emph{All shapes} column of Table~\ref{tab:nine}. Independently,
the size of a gap box at degree $b$ is
\[
 [z^{9b}]\prod_{i=1}^9 z^{i l_i}
                       (1+z^i+\cdots+z^{i(h_i-l_i)})
\]
for unit steps, with $l_1=0$, $h_1=9b$ at a root. Use steps $2i$ in a fixed parity class.

\paragraph{Algorithm for the nonic gap boxes.}
For a group of degrees $[b_-,b_+]$, take coordinates $g_2,\ldots,g_9$.
At degree $b$ the missing coordinate is forced:
$g_1=9b-\sum_{i=2}^9 i g_i$. For groups below 33 there is one root,
$0\le g_i\le\lfloor9b_+/i\rfloor$, with $g_9\le9$ after the rectangular
shift. From 33 onwards use the exterior roots just described. In detail,
read a tail from row nine upward. As long as some chart contains the
suffix, retain exactly those charts. If the next row first exceeds the
largest cap among the surviving charts, fix the suffix below it and
place that strict lower bound on this row. The higher gaps are free.
Every exterior tail has exactly one first violation and fixed suffix,
so these root classes are disjoint. The original two charts are tested
on their union, with their intersection counted once.

Here $D(H)$ denotes only the feasible pairs $(b,g)$ in a box $H$. The
following pseudocode presents the logical order of \path{gap-box.cpp}
and \path{gap-finish.cpp}. Independent whole-domain checks can be run
once for all boxes.
\begin{quote}\small
\begin{tabbing}
\hspace{1em}\=\hspace{1em}\=\hspace{1em}\=\kill
\textsc{Visit}$(H,[b_-,b_+])$\\
\>Tighten each gap bound by the total budget and bound the forced $g_1$.\\
\>Return if $D(H)$ is empty, or every point is in a proved subdomain or shift.\\
\>Bound all sources on $H$ by $U$ using its upper endpoints and degree range.\\
\>If a fixed or varying set of factors gives $Q\ge U$ throughout $D(H)$, return.\\
\>If some $g_i$ with $i\ge2$ varies, choose one of largest $i(h_i-l_i)$.\\
\>\>Set $m=\lfloor(l_i+h_i)/2\rfloor$. Visit the two children $[l_i,m]$, $[m+1,h_i]$. Return.\\
\>For every compatible $b$, insert its forced $g_1$ and form the partition.\\
\>\>Accept a proved shift, subdomain, or pointwise bound. Append every other point to $R_b$.\\[2pt]
\textsc{Finish}$(b,R_b)$\\
\>For each record, try a proved chart, then source upper bounds versus target products.\\
\>For each survivor, get exact $F$ from a shifted or complemented table, the two-column\\
\>\>formula, or the signed-strip recurrence on its complete predecessor set.\\
\>Accept $F=0$ or a target witness reaching $F$ (occurrence suffices for $F=1$).\\
\>For every remaining point query $Q\bmod P$ on its complete predecessor set.\\
\>Require its nonnegative residue to be at least $F$. Report every failure.
\end{tabbing}
\end{quote}
The $g_1$ bounds follow by subtracting the maximum or minimum tail
weight from $9b_-$ or $9b_+$. Tightening any $h_i$ spends at most the
budget left after the other gaps take their lower bounds. These constraints
preserve every feasible point. For example, the tests for the stable
first row, narrow band and bounded width are endpoint bounds for
\[
 9(\lambda_2-b)=-g_1+\sum_{i=2}^9(9-i)g_i,\qquad
 \sum_{j=3}^9\lambda_j=\sum_{i=3}^9(i-2)g_i,\qquad
 9(\lambda_1-b)=\sum_{i=1}^9(9-i)g_i .
\]
Their respective upper cutoffs are $<0$, $\le12$ and $\le81$.
The box for nonics is split
at consecutive \emph{integers}. Parity classes inside product witnesses
must all be covered for the box to pass. The octic routine above starts
from the $2^7$ fixed parities of $g_2,\ldots,g_8$ and splits at $m,m+2$
in that lattice.

For a proof of exhaustion, follow a given shape. The first-row and
rectangular shifts call an already settled degree. Otherwise it is in a
certified chart or an initial root. A whole-box return supplies a proof
for this shape. At a split exactly one child contains it, and
$\sum_{i=2}^9(h_i-l_i)$ strictly decreases. At a leaf, iterating $b$
includes its unique pair $(b,g_1)$. It then either passes a pointwise
test or enters $R_b$. Before closing the box calculation the program
compares the number of queued records with the number of deferred shapes.
The consumer reads to end of file and checks the degree of each record.
The final recurrence decreases its outer index
on every edge, down to a verified table or $C_0$. All remaining
records are compared. This proves coverage independently of how often
an attempted factor search succeeds.

The command \texttt{sh reproduce.sh coverage} checks the root
construction without building any multiplicity tables. For each root
actually emitted it verifies that the suffix below the first chart
violation is fixed and that the violation holds even at the lower
endpoint. Distinct root keys therefore prove disjointness. It computes
the cardinality of each root by the displayed generating function, and
that of the chart union by a separate bounded-row partition recurrence
and inclusion--exclusion. It checks in \emph{each} degree that their
sum plus $p_9(9b-90)$ is $p_9(9b)$. Below degree 33 the initial chart
term is zero. Containment, disjointness and this equality verify that
the roots leave no unassigned shape.

One further source estimate illustrates why a highest-weight calculation
in three variables helps with nine-row shapes. Remove $c=\lambda_9$
full columns in the label space. This leaves shape $\nu$, inner degree
$d=b-c$ and outer character $S_9^\epsilon$, either $h_9$ or $e_9$
as $c$ is even or odd. Choose $m$ with $\nu_3\ge m\ge\nu_4$, put
$\tau=(\nu_4,\ldots)$, and evaluate the character on three even
letters and $m$ odd letters all equal to one. The rectangle factorization
of a supersymmetric Schur polynomial \cite{Moens} gives on $\SL_3$
\[
 s_\nu(X\mid 1^m)=s_{\tau'}(1^m)\,
 \chi_{p,q}(X)\prod_{i=1}^3(1+x_i)^m,\qquad
 (p,q)=(\nu_1-\nu_2,\nu_2-\nu_3),
\]
where $\chi_{p,q}$ is the irreducible character of highest weight
$(p,q)$. All summands have nonnegative multiplicities. If $N$ is the
multiplicity of $\chi_{p,q}$ in the whole specialization and $K$ its
multiplicity in $\chi_{p,q}(2+\chi_{1,0}+\chi_{0,1})^m$, then
$F_b(\lambda)\le\lfloor N/(K s_{\tau'}(1^m))\rfloor$.
Pieri computes $K$ by $m$-step walks returning to $(p,q)$ in the
dominant chamber. The same numerator now bounds all compatible tails.
For very short tails one gets an exact quantity before using the
$\SL_3$ upper bound. Suppose $\nu=(\alpha,2^v,1^{u-v})$, with
$\alpha$ its first three rows. Use three even letters $X$ and two odd
letters $y,z$. The inner form has four pieces indexed by $1,y,z,yz$,
with respective characters $h_d,h_{d-1},h_{d-1},h_{d-2}$ in $X$.
The middle two pieces have odd parity. Writing $S_j^0=h_j$ and
$S_j^1=e_j$, the coefficient of $y^i z^j$ in the outer character is
\[
 R_{i,j}=\sum_{t=\max(0,i+j-9)}^{\min(i,j)}
 S^\epsilon_{9-i-j+t}[h_d]\,S^{1-\epsilon}_{i-t}[h_{d-1}]\,
 S^{1-\epsilon}_{j-t}[h_{d-1}]\,S^\epsilon_t[h_{d-2}].
\]
Here $t$ counts the factors carrying both odd letters. To extract the
ordinary tail $\tau=(2^v,1^{u-v})$, apply the Schur involution
$\omega_W$ in the tail alphabet $W$ before specializing $W=(y,z)$.
It sends $s_\tau(W)$ to $s_{(u,v)}(W)$ and the ordinary character
to the supersymmetric character $\sum_{i,j}R_{i,j}y^iz^j$ after
specialization. For each $x\in X$, its action on the Weyl cross factor is
\[
 \prod_{w\in W}(1-w/x)=\sum_{k\ge0}(-1/x)^k e_k(W)
 \xrightarrow{\ \omega_W\ }
 \sum_{k\ge0}(-1/x)^k h_k(W)=\prod_{w\in W}(1+w/x)^{-1}.
\]
Only tail degrees through $u+v$ enter the extraction. Taking the
binary Schur coefficient at $(u,v)$ now gives the exact source
\[
 [s_\alpha(X)y^uz^v]\,
 (1-z/y)\prod_{x\in X}(1+y/x)^{-1}(1+z/x)^{-1}
           \sum_{i,j}R_{i,j}y^iz^j .
\]
Here $1-z/y$ is the binary Weyl factor. This supplies exact source values for all compatible leading
three rows in a single table.

There are two different uses of modular arithmetic at this point.
For an exact two-column tail put three even and two odd letters equal
to one. The inner dimension is
$D=\binom{d+2}{2}+2\binom{d+1}{2}+\binom d2=2d^2+2d+1$. Every
relevant Schur summand contributes at least its multiplicity, so its
coefficient is at most $\binom{D+8}{9}$. Throughout $d\le39$ this is
less than the product of $2\,147\,483\,137,2\,147\,478\,017,2\,147\,473\,921$.
For the $\SL_3$ numerator $N$ one uses $m\le6$ odd letters, giving
inner dimension $\sum_{j=0}^{m}\binom mj\binom{d-j+2}{2}\le45\,040$.
Now $\binom{45\,048}{9}$ is below the product of
$2\,147\,473\,409,2\,147\,415\,041,2\,147\,396\,609,2\,147\,389\,441$.
For the $\SL_3$ calculation, parametrize the diagonal torus by
$X=(\xi,\eta,(\xi\eta)^{-1})$. After multiplication by its Weyl
denominator, the required multiplicity $N$ is the coefficient of
$\xi^{p+q}\eta^q$. Each exponent in this Laurent polynomial lies between
$-(9d+4)$ and $9d+4$, with $9d+4<512$. Hence distinct exponents remain
distinct modulo $1\,024$, and evaluations on the $1\,024$-by-$1\,024$
root-of-unity grid recover this coefficient. Chinese remaindering into $[0,\prod p_i)$ then gives the
integer itself in both calculations. By contrast, the final target query in
\textsc{Finish} needs only a certified lower bound. A target residue
below $F$ would leave that shape uncertified. Exact integer evaluation
can then decide the inequality. For a single requested shape, the
arbitrary-precision program \path{anc/corrections.py} with outer degree $b$,
inner degree $9$ and all parts of $\lambda$ also gives the exact target
by its first-row expansion. All terminal residue comparisons in
the stated window pass. The two-column extraction is implemented in
\path{a9/ternary-column.cpp} and the transform for $N$ in \path{a9/sl3-source.cpp}.

\begin{table}[ht]
\centering\small
\caption{Nonic coverage in the last seven degrees. The exterior roots
omit the rectangle-shift region and the two initial tail charts.
The last column counts outer-degree-nine source queries after the tail
reductions. No residual point required a direct target query.}\label{tab:nine}
\begin{tabular}{rrrrr}
\toprule
$b$ & All shapes & In exterior roots & Residual shapes & Source queries\\\midrule
33 & 7\,373\,101\,306 & 6\,841\,115\,439 & 223\,307 & 98\,808\\
34 & 9\,211\,273\,001 & 8\,490\,842\,466 & 240\,792 & 96\,529\\
35 & 11\,438\,472\,431 & 10\,472\,693\,690 & 153\,595 & 99\,131\\
36 & 14\,123\,231\,487 & 12\,841\,023\,305 & 170\,528 & 93\,692\\
37 & 17\,343\,849\,799 & 15\,657\,128\,883 & 192\,188 & 99\,332\\
38 & 21\,189\,497\,270 & 18\,989\,912\,623 & 154\,836 & 92\,648\\
39 & 25\,761\,368\,359 & 22\,916\,561\,076 & 181\,505 & 101\,462\\
\midrule
Total & 106\,440\,793\,653 & 96\,209\,277\,482 & 1\,316\,751 & 681\,602\\
\bottomrule
\end{tabular}
\end{table}
For $22\le b\le32$ the same comparison uses between $597\,468$ and
$2\,098\,726$ residual shapes per degree, with direct target queries
when needed. In Table~\ref{tab:nine} all residual targets pass via
products once the source has been bounded or computed. For example at
$b=38$, $\lambda=(113,113,110,1^6)$, the suffix $(1^6)$ fits both
long tail charts. Row three is the first violation, since $110>90$.
The root fixes that suffix and requires $g_3\ge90$. The actual gaps
are $(0,3,109,0,0,0,0,0,1)$. In the residual comparison removing one
column gives
$F_{38}(\lambda)=[s_{(112,112,109)}]e_9[h_{37}]=464\,908\,317$.
The degree-nine factor $(25^3,1^6)$ occurs (its diagonal multiplicity
is 43). The residual ternary factor $(88,88,85)$ in degree 29 has
multiplicity $4\,313\,130\,736\,258$, already exceeding the source.

\subsection{Decic degrees through fourteen}
Apart from the identity at $b=10$, full ten-row tables cover
$12\,541\,802$, $23\,785\,645$, $43\,211\,575$ and $75\,611\,815$
partitions at $b=11,12,13,14$. For $12\le b\le14$ the source entries have at
most $73,76,80$ bits, respectively. One way to bound each multiplicity
of $h_n[h_d]$ is by the square root of the number of double cosets of
$S_d\wr S_n$ in $S_{nd}$, the sum of the squares of the multiplicities
in the permutation character. The double cosets are $n$-by-$n$
nonnegative intersection matrices with all margins $d$, up to row
and column permutations. Sort rows; all but the last row determine
the remaining one. This gives at most
$\binom{\binom{n+d-1}{d}+n-2}{n-1}$ possibilities. At $(n,d)=(10,b)$
its square root gives the three stated bounds. Thus the modular source
tests suffice. There are zero negative comparisons in all four degrees.

\subsection{Full tables through order twelve}\label{sec:quotients}
For the nine pairs in Table~\ref{tab:new} we use the Newton recurrence
of Section~\ref{sec:finite} with all $a$ variables. We describe the
summation in detail so the tests can be implemented using only integer
arrays. At step $i$ group the exponents of the alternant by residues
modulo $i$. A group of size $h$ and residue $c$ has descending list
$c+i(\eta_j+h-j)$, $1\le j\le h$. Fix the group sizes, and concatenate
the lists in a common order at both ends. Write $\epsilon(\eta)$ for
the sign of sorting the concatenation back into descending order.
The block determinant from an input $\alpha$ to $\eta$ is one if
$\eta_j\ge\alpha_j\ge\eta_{j+1}$ throughout the group, with last lower
bound zero, and zero otherwise. Indeed its rows are nested suffixes
and their lengths must be $h,h-1,\ldots,1$. Only the two sorting signs
remain.

The following loop computes one full table of $h_n[h_d]$. All arithmetic
on coefficients is modulo $P$. The index of a tuple is obtained by
sorting its exponent list and subtracting $(a-1,\ldots,0)$.
\begin{quote}\small
Start with $T_0(0)=1$. For $j=1,\ldots,n$ initialize $T_j$ to zero on
partitions of $jd$ into at most $a$ parts. For each $i=1,\ldots,j$
and each weak composition of $a$ into $i$ group sizes, compute the
weight $w$ of the concatenated output tuples by subtracting the sum
of the zero-tuple exponents from $jd+\binom a2$ and dividing by $i$.
Skip nonintegral $w$ and $w<d$. Gather $T_{j-i}$ at all concatenated
tuples of weight $w-d$, multiplying by the input signs. For every
output tuple of weight $w$, sum these entries over the interlacing
bounds above and add the sum times its output sign to $T_j$.
After all steps $i$, divide $T_j$ by $j$.
\end{quote}
For a batched sum fix the output suffix and store sums over matching
input suffixes indexed by the remaining input prefix. If the remaining
output weight is $s$ and the prefix deficit is $q$, the input prefix
has weight $s-q$. Sweep the next output coordinate $v$ upwards from
its lower bound. Add the slice with corresponding input coordinate
$v$ to the preceding answer at $v-1,q+1$, since
$s-(v-1)-(q+1)=s-v-q$. Retain only legal prefixes. For indexing,
if coordinate $m$ has position $h$ within its group, prefix counts
satisfy $N_m(s)=N_{m-1}(s)+N_m(s-h)$ by subtracting one in that group
when the last part is positive. Use $N_0(s)={\bf1}_{s=0}$ and zero
for negative weights. Thus a lower bound $v$ on that last part selects
the final $N_m(s-hv)$ entries in increasing last-coordinate order.

\begin{table}[ht]
\centering\small
\caption{Full comparisons with $P_1=2^{107}-1$, $P_2=2^{96}-5$.
The last column counts equal residues. No target residue is smaller
than the source.}\label{tab:new}
\begin{tabular}{@{}rrcrrr@{}}
\toprule
$a$&$b$&$P$&Shapes&Bound on $F_b^2$&Equal residues\\
\midrule
10&15&$P_1$&128,005,367&$<2^{165}$&3,220\\
10&16&$P_1$&210,440,370&$<2^{171}$&3,264\\
10&17&$P_1$&337,012,795&$<2^{176}$&3,309\\
10&18&$P_2$&527,142,353&$<2^{181}$&3,354\\
11&12&$P_1$&96,225,037&$<2^{172}$&11,385\\
11&13&$P_1$&185,064,559&$<2^{180}$&6,457\\
11&14&$P_1$&341,752,667&$<2^{188}$&5,671\\
11&15&$P_2$&608,889,106&$<2^{172}$&5,564\\
12&13&$P_2$&748,935,563&$<2^{184}$&21,321\\
\bottomrule
\end{tabular}
\end{table}

Both moduli are coprime to every divisor $j$ used with them.
Compute $(n,d)=(a,b),(b,a)$ and compare the least nonnegative residues
entrywise. The preceding double-coset bound gives the fifth column
except in the last two rows. For these, apply Burnside averaging to
column permutations on row multisets. For a permutation of cycle type
$\rho$, let $o_j$ count its length-$j$ orbits on weak compositions
of $b$ into $a$ parts. Compute them successively by
\[
 \sum_{j\mid k}j o_j=[x^b]\prod_{v\in\rho}
 (1-x^{v/\gcd(v,k)})^{-\gcd(v,k)},\quad 1\le k\le a .
\]
The right side counts rows fixed by the $k$th power. An upper bound
on fixed multisets is $[z^a]\prod_{j=1}^a(1-z^j)^{-o_j}$, dropping
column sums. Average the minimum of this and the sorted-row bound
above with weights $1/z_\rho$, where $z_\rho$ is the centralizer order.
This gives the last two bounds. Thus every source residue is exact
and every target residue is a lower bound.

\begin{proof}[Conclusion of Theorem~\ref{thm:fixed}]
At orders $7,8,9$ Verification~\ref{ver:windows} reaches $35,48,39$,
respectively. Verifications~\ref{ver:seeds} and~\ref{ver:ten}, followed
by Proposition~\ref{prop:chain}, give surjectivity of $\mu$ from
$23,31,40,50$. In particular the last finite nonic window ends at
exactly the predecessor of its canonical seed. Table~\ref{tab:new} completes the low-degree ranges in orders
ten through twelve. Complete reducibility and the row bound give
the stated embeddings in every dimension.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:small}]
Use the known cases through order six \cite{CIM,Ikenmeyer,Six} and
Theorem~\ref{thm:fixed}. For $a=10,11,12$ the first degrees beyond
the low tables are $19,16,14$, respectively, and $13\cdot14>168$.
Also $a+b\le25$ implies $ab\le156$.
For $(a,B)=(10,18),(11,15),(12,13)$ and $b>B$ with $\lambda_2\le B$,
put $\mu=\bar\lambda$. Then $aB-|\mu|\ge B$ when $\ell(\lambda)\le a$.
The source has the same multiplicity at $(aB-|\mu|,\mu)$ by
\eqref{eq:complement}. Multiplication by $(x_1^a)^{\odot(b-B)}$
embeds the corresponding target highest weight space into the desired one.
\end{proof}

\appendix
\section{A common recurrence for the two fixed-tail characters}\label{sec:charts}
Let $X=(1,z)$, let $Y$ be the tail alphabet, let $\tau$ have size $t$,
and let $C_\tau$ be the alternating extraction of
Section~\ref{sec:finite}. Fix $a,\tau$ and choose either family of
characters $\Phi_b=h_a[h_b]$ or $\Phi_b=h_b[h_a]$.
The sequence $c_b(z)=C_\tau(\Phi_b)$ satisfies
\begin{equation}
       \left(\prod_{j=0}^a(E-z^j)c\right)_b=0,\qquad
       (Ec)_b=c_{b+1},\qquad b\ge\max\{\tau_1,t-a\}.
 \label{eq:tailrec}
\end{equation}
The following proof also describes how to evaluate the characters
when a tail falls outside the range of this recurrence.

For the source put $H(Y)=\sum_{j\ge0}h_j(Y)$ and $w=z^{b+1}$. Then
\[
 h_b(1,z,Y)=\sum_{j=0}^b h_j(Y)\frac{1-z^{b-j+1}}{1-z}.
\]
Extending the sum to infinity gives the virtual alphabet
$A=(H(Y)-wH(Y/z))/(1-z)$. When $b\ge\tau_1$ the extension is exact
after plethysm and extraction at $\tau$: in an Adams term $p_i[h_j]$
all Schur constituents already occur in $h_j^i$, so have width at
least $j$. This support statement follows by writing the Adams operation
as the trace of an $i$-cycle on the tensor power. Further multiplication
only adds cells. Newton's identity for $h_e[A]$ involves
\[
 p_i[A]=\frac{H(Y^i)-w^iH(Y^i/z^i)}{1-z^i}.
\]
Thus $h_a[A]$ is a polynomial in $w$ of degree at most $a$ over
$\mathbb Q(z)$ after truncating to subshapes of $\tau$. The accumulated
denominators divide $\prod_{j=1}^a(1-z^j)$ by Newton induction.
The factors $(1-z)\prod_{y\in Y}(1-y)(1-y/z)$ now give the required
source Laurent polynomial.

For wider tails the exact alphabet is $A+C_b$ with
\[
 C_b=\sum_{j\ge b+2}h_j(Y)(z^{-1}+\cdots+z^{-(j-b-1)}).
\]
In $h_a[A+C_b]=\sum_e h_{a-e}[A]h_e[C_b]$ it suffices to keep
$e\le m$ whenever $\sum_{i=1}^{m+1}\tau_i<(m+1)(b+2)$. Indeed,
the first $m+1$ horizontal strips from correction factors give a
shape having at most $m+1$ rows and at least $(m+1)(b+2)$ cells.
The tensor-power support argument applies to each symmetric power.
The first correction is multiplication by $C_b$ against $h_{a-1}[A]$;
the second is $(C_b^2+p_2[C_b])/2$ against $h_{a-2}[A]$. Each
strip contributes an interval in the second-row index. In the Adams
term $p_2[C_b]$ the indices in the interval have step two.
This is the source computation for the extended tail charts.

For the target separate $\Sym^a(X\oplus Y)$ into its binary part
and $M=\bigoplus_{j=1}^a\Sym^{a-j}X\otimes\Sym^j Y$. Each factor
from $M$ contributes at least one tail cell. With
$A_{e,\tau}=[s_\tau(Y)]h_e[M]\prod_{y\in Y}(1-y)(1-y/z)$,
\[
 C_\tau(h_b[h_a])=(1-z)\sum_{e=0}^{\min(b,t)}A_{e,\tau}
                    \prod_{j=1}^a\frac{1-z^{b-e+j}}{1-z^j}.
\]
The product is the character of $\Sym^{b-e}(\Sym^a X)$.
For $b\ge t-a$ extending the sum to $t$ adds only zero terms,
since $1\le e-b\le a$ makes a numerator vanish.
The expression is then a polynomial of degree at most $a$ in $z^b$.
This gives \eqref{eq:tailrec} on both sides. A table generated from
these formulas supplies all second rows of its fixed tail, and all
these entries can be reused as factors in \eqref{eq:variable}.

\section{Reproduction and formalization}\label{sec:reproduce}
The Python code in Section~\ref{sec:frames} checks the $7\,472$
frame degrees and the $243$ overlapping prime intervals. It uses
only Python~3 with assertions enabled. For the nine residue-group
tables, Section~\ref{sec:quotients} gives the algorithm, moduli,
precision certificates and expected counts. Each comparison can be
run separately. For instance the largest final layer, at $(12,13)$,
has $748\,935\,563$ entries. They occupy about $8.37$ GiB at twelve
bytes per residue. One can store completed layers on disk, reading
one predecessor at a time, and stream one final table against the other.

The accompanying directory \path{anc/} contains the rank
programs, the nonic coverage inputs, and the row selections for two
centered decic minors and all 58 projected decic minors.
\path{anc/README.md} gives the commands for each stage. For the independent decic checks, run the following
from the archive's \path{anc/a10/} directory with NumPy and python-flint.
{\small
\begin{verbatim}
python check-centered-minor.py decic-20-4.json
python check-centered-minor.py decic-37-9.json --size 2048
\end{verbatim}
}
The first command gives the full determinant $236\bmod239$ in size
$1\,013$, the second the leading determinant $125\bmod239$ in size
$2\,048$. To compute the entire $391\,089$-square determinant on the
CPU, replace \verb|--size 2048| with \verb|--scratch /path/to/disk|
on a disk with about 77 GB free.

The \href{https://github.com/Galuisss/foulkes-verification}{verification repository} contains the C++ programs,
the finite comparison inputs and the Lean project. Run the following commands
from that repository's root.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Command & calculation\\
\midrule
\texttt{sh reproduce.sh seed-preimages} & four exact integer preimages for the depth-three theorem\\
\texttt{sh reproduce.sh seven} & finite window at order seven\\
\texttt{sh reproduce.sh eight} & finite window at order eight\\
\texttt{sh reproduce.sh nine} & finite window at order nine, including $b=10,11,12$\\
\texttt{sh reproduce.sh ten} & full decic tables through degree fourteen\\
\texttt{sh reproduce.sh frames} & finite frame degrees and prime intervals\\
\texttt{sh reproduce.sh tables} & nine residue-group tables in orders ten through twelve\\
\texttt{sh reproduce.sh seeds} & rank inputs for orders six through nine\\
\texttt{sh reproduce.sh decic} & decic branching, centered equations and ranks\\
\texttt{sh reproduce.sh coverage} & nonic interval and root coverage, degrees 18--39\\
\texttt{sh reproduce.sh minor} & CPU replay of nonic and decic minors\\
\bottomrule
\end{tabular}
\end{center}
The CPU calculations use GNU C++17 with OpenMP and Python 3.
The coefficient utilities in \path{anc/a10/} also use NumPy. The rank calculations use NumPy,
CUDA PyTorch and Triton. They generate their own split points and perform
elimination over the stated finite field. The largest centered matrix
has 391\,089 columns, and its saved pivot blocks occupy about 77 GB of
scratch disk. The verification scripts specify the working directory
and compiler switches. Compiling the paper requires only the LaTeX source files.

The repository's \texttt{minor} command also computes the full nonic
determinant of size $4\,796$ modulo $251$. The two centered decic row selections
are stored as NumPy archives there and as JSON in the submission.
To regenerate the largest selection, run in \path{verification/a10/}
with NumPy 2.5.4, PyTorch 2.11.0 (CUDA 12.8) and Triton 3.6.0.
{\small
\begin{verbatim}
export FOULKES_RANK_PRIME=239
python centered-rank.py 37 9 --slab 16384 \
    --scratch /path/to/disk --minor decic-37-9.npz
\end{verbatim}
}
Row numbers count from zero across all candidate slabs of that layer.
For the other production ranks, the programs regenerate the rows and
select pivots from the stated samplers, ordered bases and slab schedules.

For the balanced decic calculation, \path{anc/a10/projected-types.tsv}
lists the three row lengths, multiplicity, batch size, elimination
slab size and choice of basis for each shape. Compile the C++17 listing in
\path{anc/a10/projected-row.md} to generate the root
operators. Run \path{anc/a10/projected-rank.py} with the listed parameters
and the corresponding JSON certificate as its \verb|--replay| argument.
The program regenerates the evaluations, performs full modular elimination,
and compares every pivot row index with the stored sequence. The
three-root and binary-basis commands are in \path{anc/README.md}.

The Lean~4 proofs use the symmetric-power and canonical-map construction
of \cite{Quadratic}. In the notation of that construction,
$\mu_{a,b}$ is \texttt{foulkesHowe V b a}.
The variable-depth proof uses
\path{Foulkes.VariableKernel.common_kernel} for Theorem~\ref{lem:cubic}
in the polarized model. Its first-row cutoff is expressed by
symmetrizing any $b+d$ tensor positions.
In the namespace \path{Foulkes.VariableDepth},
\texttt{frame\_interpolation} proves the frame construction,
\texttt{log\_surjectivity} gives the asymptotic assertion of
Theorem~\ref{thm:uniform}, and
\texttt{explicit\_surjectivity\_large} gives the explicit assertion
for $a\ge7500$, including the prime intervals.
The entry \texttt{explicit\_surjectivity} takes the finite parameter
checks for $28\le a<7500$ as a hypothesis. The asymptotic theorem and
the large-order theorem use only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}, including the
number-theoretic inputs.

The depth-three proof in the verification repository is independent
of the prime-interval argument. The declaration
\path{Foulkes.ThirdBoundary.canonical_surjective_three_below_square}
in \path{FoulkesCert.SmallSeeds.Theorem} proves Theorem~\ref{thm:three}
with its stated quantifiers on $a,b,V$. From the Lean project root, run
\verb|lake build FoulkesCert.SmallSeeds.Theorem| to build this entry point.
At $a=8$, $b=46$, the formal proof uses exchange symmetry of a pair
of columns in even degree to lower the single-shear bound from degree
five to four. The determinant exponent
is then $46-4\cdot7=18$, enough for the mixed third shears, which require
$3(7-2)=15$. Below order eight, Lean uses the base cases $a\le3$ and
checks one explicit integer preimage in each of orders four through
seven. This proves Theorem~\ref{thm:three} independently of the
modular rank tests of Section~\ref{sec:ranks}.
The axiom audit for the all-arity theorem lists only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The project also formalizes McKay propagation
and the marked-seed transfer. For the fixed-order bound $b=50$ the
balanced decic image membership is established by the modular ranks
of Section~\ref{sec:ranks}. A separate formal finite comparison at
$(7,8)$ checks both complete Newton tables and all 31\,275 final
inequalities in the kernel, with the same three axioms.
The full windows of Section~\ref{sec:finite} are computational.

\end{document}